%% file: main.tex
\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb}
\usepackage[letterpaper,margin=1.15in,headheight=14pt,headsep=18pt]{geometry}
\usepackage{microtype,booktabs}
\usepackage[svgnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=DarkSlateGray,urlcolor=MidnightBlue,
  pdfauthor={Jianuo Xu},pdftitle={Terminal spectra and large global solutions for supercritical dissipative SQG}]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\N}{\mathbb N}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\wh}{\widehat}
\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\eps}{\varepsilon}

\newcommand{\D}{\mathcal D}
\newcommand{\Y}{\mathcal Y}

\newcommand{\M}{\mathcal M}

\newcommand{\code}[1]{\texttt{\small #1}}

\allowdisplaybreaks[2]
\title[Terminal spectra for supercritical SQG]{Terminal spectra and large global solutions\\ for supercritical dissipative SQG}
\author{Jianuo Xu}
\date{26 December 2026}
\thanks{\copyright\ 2026 Jianuo Xu. Distributed under the Creative Commons Attribution 4.0 International License.}
\begin{document}
\begin{abstract}
For unforced supercritical dissipative SQG on the square torus we prove a
necessary spectral condition at a finite first loss of smoothness.
A truncated Hamiltonian has a uniform lower bound at every sufficiently
large dyadic cutoff throughout a final interval, including on the weak
terminal trace. Tracking successive contacts at smaller cutoffs gives
a stronger inequality with a logarithmic weight on the low frequencies.
The estimates imply logarithmic growth of the squared
critical Sobolev norm and divergence even after certain logarithmic
weakenings. A separate comparison detects possible loss of energy at
the endpoint. We also give an initial-data criterion for global regularity
around the lowest eigenspace. It permits arbitrarily large amplitude
and arbitrarily large critical Sobolev tails in data that generate new
Fourier modes. For compressed profiles $A F(x,Ky)$ of Gevrey
order $1/\gamma$ we obtain global smoothness up to amplitudes
$c\nu K^{\beta+\gamma-1}$, including profiles with a nonzero
vertical average and small perturbations of the full period.
We also give a signed transfer test for a first loss of smoothness.
In a family of global solutions near a decaying shear, both the
integrated excess transfer and the amplification factor of each
fixed homogeneous Sobolev norm of order greater than $5/2$ can
be arbitrarily large on short time intervals.
Here $\nu\Lambda^\beta$ is the dissipation.
On the plane we exclude two classes
of affine similarity profiles. A weighted Fisher information estimate
also rules out time-dependent compressive slopes with bounded information
along a sequence of times going to the infinite past.
We specify which results have been formalized in Lean~4.
The existence of a singular solution and global regularity for arbitrary
smooth data remain open in this work.
\end{abstract}
\maketitle
\input{introduction}
\input{equation}
\input{transfer}
\input{persistence}
\input{ladder}

\input{consequences}
\input{jump}
\input{global}
\input{oscillatory}

\input{moving}

\input{sheet}
\input{fisher}

\input{odd}
\input{directed}
\input{shear}
\input{verification}
\input{references}

\end{document}

%% file: introduction.tex
\section{Introduction}\label{sec:intro}

Let $\T^2=(\R/2\pi\Z)^2$, equipped with probability Haar measure.
We study
\begin{equation}\label{eq:sqg}
 \partial_t\theta+u\cdot\nabla\theta+\nu\Lambda^\beta\theta=0,
 \qquad u=J\nabla\Lambda^{-1}\theta,\qquad
 \theta(0)=\theta_0 .
\end{equation}
Here $J(x_1,x_2)=(-x_2,x_1)$, $\Lambda=(-\Delta)^{1/2}$, $\nu>0$,
$0<\beta<1$, and the datum is smooth, real and mean zero. The
zero mode of $\Lambda^{-1}$ is set to zero. We use the maximal
smooth solution and denote its lifespan by $T\in(0,\infty]$.
In particular $T<\infty$ means that no smooth solution with the
given datum exists on the closed interval $[0,T]$.

Two questions motivate the estimates below. If a finite first
singularity occurs, what must still be visible in a weak snapshot at
the endpoint? Conversely, how much high-frequency oscillation can one
permit in a global solution with a given large low-frequency mode?
Both questions involve a distinction between the energy accumulated
over many scales and the energy seen at a single scale.

The whole-plane scaling of \eqref{eq:sqg} preserves the homogeneous
Sobolev norm of order $2-\beta$. It also preserves the H\"older
seminorm of order $1-\beta$. The maximum principle and the $L^2$
balance control neither quantity uniformly at small scales. For a
smooth solution the time of existence can be bounded from below by
a function of a higher norm. A corresponding lower bound on that
higher norm near a putative singularity allows all the growth to
move out to arbitrarily high frequencies. In particular such a bound
alone gives no information on the weak trace.

Write $a_k(t)=\wh\theta(k,t)$, $r=|k|$, $s=2-\beta$, and omit the
zero mode from sums. A quantity of interest is
\begin{equation}\label{eq:U}
 U_N(a)=\sum_k \min(r,N)^\gamma\min(1,N/r)|a_k|^2,
 \qquad 2s<\gamma<4,\qquad e=\gamma-2s .
\end{equation}
The weight equals $r^\gamma$ up to $N$ and $N^{\gamma+1}/r$ beyond
$N$. The second part permits passage to a weak terminal trace.
Throughout, dyadic cutoffs are $N=2^j$ with $j\in\N_0$.

\begin{thm}[Persistence at a finite endpoint]\label{thm:floor}
Fix $\beta,\nu,\gamma$ as above. There are positive constants $K$
and $c$ such that if $T<\infty$, then for every sufficiently large
dyadic $N$,
\begin{equation}\label{eq:main}
 U_N(a(t))\ \ge\ c N^e
 \qquad\text{for } T/2\le t\le T,\quad \nu N^\beta(T-t)\le K .
\end{equation}
Here $a(T)$ is the Fourier sequence of the weak $L^2$ limit at $T$.
The entry cutoff may depend on the initial mass and $T$. One may take
$\gamma=4-\beta$ for every $0<\beta<1$. For $3/4\le\beta<1$ and
$\gamma=3$ one can take
\begin{equation}\label{eq:constants}
 K=256,\qquad
 c=\frac{(\nu/2^{32})^2}{128\exp(512+131072\exp(1024))}.
\end{equation}
\end{thm}

This estimate holds simultaneously for many cutoffs at each late
time. It does not require an upper bound on the rate of blowup.
It controls a weighted sum of frequencies on both sides of each
cutoff. A lower bound for every individual annulus would be stronger.

There is a stronger estimate near the upper endpoint $\gamma=4$.
A direct use of Cauchy--Schwarz to bound $\sum_{r\le N}r|a_k|$
costs a factor growing with $N$ at that endpoint. Instead, we follow
the order in which the solution hits a family of levels. This gives
a penalty that depends on the distance from the observed cutoff.

\begin{thm}[An estimate with logarithmic weights]\label{thm:ladder}
Let $0<\beta<1$ and $\nu>0$. Put $N=2^J$, $M_i=2^{-i}N$ and
\[
 H_M(a)=\sum_k\frac{\min(r,M)^5}{\max(r,M)}|a_k|^2 .
\]
If $T<\infty$, then for all sufficiently large $J$,
\begin{equation}\label{eq:ladder}
 \sum_{i=0}^J(1+i)\sqrt{H_{M_i}(a(t))}\ge c_\beta\nu N^\beta
 \qquad (T/2\le t\le T,\ \nu N^\beta(T-t)\le1).
\end{equation}
In particular for each $\alpha>0$, on this same interval,
\begin{equation}\label{eq:logfloor}
 \sum_{r\le N} r^4\big(1+\log_2(N/r)\big)^{3+\alpha}|a_k(t)|^2
   +N^5\sum_{r>N}\frac{|a_k(t)|^2}{r}
 \ \ge\ c_{\beta,\alpha}\nu^2 N^{2\beta}.
\end{equation}
The constants are strictly positive and depend only on the
indicated parameters.
\end{thm}

Dividing~\eqref{eq:logfloor} by $N^{2\beta}$ and comparing weights
implies~\eqref{eq:main} for every fixed admissible $\gamma$ with
$K=1$. Section~\ref{sec:ladder} gives a single spectrum satisfying
the earlier requirements for all those powers and violating even
the version of~\eqref{eq:logfloor} with exponent ten.

For $i\ge0$ set
\[
 d_i(a)^2=\sum_{2^i\le r<2^{i+1}} r^{2s}|a_k|^2 .
\]
By orthogonality and finite overlap, $\norm{(d_i)}_{\ell^q}$ is
equivalent to the usual homogeneous $B^s_{2,q}$ norm on mean-zero
functions, also for $0<q<1$.

\begin{cor}[Critical growth and terminal divergence]\label{cor:growth}
If $T<\infty$, then for every $0<q<\infty$,
\begin{equation}\label{eq:qrate}
 \liminf_{t\uparrow T}
 \frac{\sum_i d_i(a(t))^q}{\log(1/(T-t))}>0 .
\end{equation}
For any nonnegative nonincreasing sequence $(b_i)$ with
$\sum_i b_i=\infty$,
\begin{equation}\label{eq:weighted}
 \sum_i b_i d_i(a(T))^q=\infty,\qquad
 \lim_{\substack{t\uparrow T\\m\to\infty}}\ \sum_{i<m} b_i d_i(a(t))^q
 =\infty .
\end{equation}
The two limits in the second expression can be taken independently.
In particular, the trace is outside the subspace defined by
$d_i\to0$.
\end{cor}

For $\beta=3/4$ the squared $\dot H^{5/4}$ norm thus grows at least
logarithmically. Even after division of the squared Fourier weights
by $1+\log(1+r)$ the sum diverges at least as a double logarithm.
We prove quantitative versions in Section~\ref{sec:consequences}.

The argument combines two cancellations. On triples wholly above
the cutoff, the mass and the Hamiltonian each give exact cancellation.
On triples crossing the cutoff, the difference of two nearby weights
moves the derivative to a low frequency. These estimates first force
a large truncated mass at a time comparable to $N^{-\beta}$ before
the endpoint. A quotient of the two moments then controls the rate
at which the truncated Hamiltonian can decrease. The difficulty in
using this quotient is that it can be arbitrarily large at a single
time. We obtain a bound at a last crossing by smoothing at half the
cutoff during an earlier interval. The intervals are nested and use
one threshold for all cutoffs below a given target.

A related question is whether a weak terminal trace could carry
strictly less mass than the left limit. Proposition~\ref{prop:jump}
gives a necessary condition for such a jump. For instance, at
$\beta=3/4$, membership of the trace in $B^{1/6}_{2,\infty}$
suffices for strong $L^2$ convergence. This leaves a full derivative
of regularity, and more, between this assertion and a continuation
criterion.

We also prove a global result. The explicit conditions are given in
Theorem~\ref{thm:global}. The following consequence describes the size
of its initial-data class.

\begin{thm}[Large global solutions]\label{thm:large}
For each $0<\beta<1$, $\nu>0$ and $M>0$ there exist $m>M$ and an
integer $n\ge2$ such that for every $R\ge1$ and $H>0$ there is a
real mean-zero trigonometric polynomial $\theta_0$ with
\[
 \wh\theta_0(1,0)=m,\quad \theta_0(0)>2m,\quad
 \norm{\theta_0}_2>M,\qquad
 \sum_{|k|>R}|k|^{2s}|\wh\theta_0(k)|^2>H^2 .
\]
Its solution is smooth for all time. Moreover,
$\wh\theta_0(1,n)=0$ and $\wh\theta(1,n,t)\ne0$ for all
sufficiently small positive times.
\end{thm}

The nonlinear interaction matters in this example. The first
eigenspace alone would evolve by the linear equation. Our estimates
allow small critical energy in each higher shell with no prescribed
bound on their number. The coefficient $m$, the generated mode and
the parameters in the stability criterion are fixed before $R,H$.

A second family permits large amplitudes on individual high shells.
Let $K$ be a positive integer and prescribe the shape \emph{before}
compressing its second coordinate. Our convention for Gevrey order
is $1/\gamma$ when the Fourier bound uses a power $\gamma$.

\begin{thm}[A compressed profile with a large mean]\label{thm:moving}
Let $0<\beta<1$, $0<\gamma\le1$, and $a,M>0$.
For every smooth real mean-zero profile $F$ satisfying
\[
         |\wh F(j,m)|\le M e^{-a(|j|+|m|)^\gamma}
                      \qquad(j,m\in\Z),
\]
the solution is global and smooth for data satisfying
\begin{equation}\label{eq:moving-input}
 \theta_0(x,y)=A F(x,Ky)+b(x,y),\qquad
 |A|\le c\nu K^{\beta+\gamma-1},\qquad
 \norm b_{H^6}\le c\nu e^{-aK^\gamma}.
\end{equation}
Here $b$ is any smooth real mean-zero perturbation on the full
square torus, and $c>0$ depends only on $\beta,\gamma,a,M$.
\end{thm}

For instance, at $\beta=3/4$ the admissible amplitudes grow like
$K^{1/2}$ for $\gamma=3/4$ and $K^{3/4}$ for analytic profiles.
The vertical average of $F$ is unrestricted within the displayed
bound. For $F=\cos x+\cos y$ and $b=0$, the ratio of the initial
transport and dissipation norms in $L^\infty$ is
$|A|(K-1)/(\nu(1+K^\beta))$. It can grow linearly in $K$.
Corollary~\ref{cor:two-fast} gives a separate explicit amplitude
constant and a quantitative transfer estimate for two nonparallel
fast waves.

\paragraph{Signed transfer and growth along global solutions.}
There is a second way to test a putative singularity.
In each triad we divide the signed change of the order-three Sobolev
energy between the two larger frequencies. Given an output $q$,
write $R_q(N,t)$ for the resulting rate from triads whose shortest
member has length greater than $N$.
Theorem~\ref{thm:net} gives a necessary and sufficient condition
for nonextension on a smooth trajectory. In particular a finite
first loss at $T$ forces
\[
 R_q(N,t)>\nu |q|^\beta+c/(T-t)
\]
at arbitrarily late times. Theorem~\ref{thm:transport-rate}
allows any $0<c<2$ and selects a cutoff comparable to
$(T-t)^{-1}$, with constants depending on the initial amplitude.

How large can transfer be without breakdown?
Theorems~\ref{thm:shear-stable} and~\ref{thm:shear-growth} give
global solutions starting with two perpendicular waves on which
the amplification factor of the homogeneous $H^s$ norm can exceed
any prescribed number for every fixed $s>5/2$. For $\beta=3/4$
and $s=3$ we obtain a factor at least a constant times
$(A/\nu)^{2/7}$, where $A$ is the amplitude parameter in
\eqref{eq:shear-data}. Even the integrated positive excess over
damping can be arbitrarily large on a short interval
(Corollary~\ref{cor:net-large}). These conclusions vary the
initial data while keeping $\beta$ and $\nu$ fixed.

\subsection{Relation to previous results}

\paragraph{The exponent and the data.}
We use the order of $\Lambda$, so that $(-\Delta)^\alpha$ has
order $\beta=2\alpha$. At $\beta=1$ the periodic modulus argument of
Kiselev, Nazarov and Volberg~\cite{KNV} gives global regularity for
arbitrary smooth data. Dabkowski, Kiselev and Vicol~\cite[Theorem 1.1]{DKV}
retain order-one dissipation and allow a slowly growing velocity
multiplier. Dabkowski, Kiselev, Silvestre and Vicol~\cite{DKSV}
also treat the usual velocity with weaker dissipation. In their
kernel notation a fixed power $m(r)=r^{-\beta}$ gives
$\int_0^1m(r)\dd r<\infty$, whereas the modulus argument requires
divergence. For the power equation, Coti Zelati and Vicol~\cite[Theorem 1.1
and Corollary 1.2]{CZV} obtain global existence on the torus for
large data by choosing the exponent close enough to one in terms of
an initial norm bound. Here one can fix the power before choosing
the amplitude, at the cost of restrictions on the spectrum.

Liu, Pan and Wu~\cite{LPW} construct large solutions on the plane
using localization near a circle in frequency space. Bulut and
Dong~\cite{BD} treat perturbations of radial data on the plane.
Our periodic criterion uses the gap above the first eigenvalue,
small mass in excess of the Hamiltonian, and a critical bound on
each higher shell. The examples in Theorem~\ref{thm:large} use
many widely separated shells. Smallness of the sum of their
critical energies would be a stronger requirement.

\paragraph{Compression in one coordinate.}
Zhang and Li~\cite[Theorem~1.1]{ZL} allow a large heat flow on
$\R^2$ supported in a fixed frequency annulus. They impose
smallness conditions on the initial remainder and on the
time integral of the transport term of that heat flow in $H^3$.
To see the difference in the mechanism, take the periodic heat
flow $h$ from $A(\cos x+\cos Ky)$, with $K\ge2$. Directly,
\[
 \int_0^\infty \norm{(J\nabla\Lambda^{-1}h)\cdot\nabla h}_{L^\infty}\dd t
     =\frac{A^2(K-1)}{\nu(1+K^\beta)} .
\]
Even this weaker integral can be arbitrarily large in
Theorem~\ref{thm:moving}. We follow the shear of the vertical
average and estimate the remaining transport in the moving variables.
The amplitude bound is uniform over all profiles with the indicated
Fourier envelope.

Li and Zhao~\cite[Theorems~1.1 and~1.3]{LZ} study the linearized
dynamics about a decaying sinusoidal shear on a rectangular torus
at orders $\beta=1,2$. They also discuss general powers for the
frozen operator in \cite[Section~1.3]{LZ}.
For the nonlinear supercritical equation on the plane,
D.~Li~\cite[Theorem~1.1]{Li} proves local Gevrey smoothing from
critical $H^{2-\beta}$ data at unit viscosity.
In our proof Gevrey decay in the uncompressed coordinates is an
initial assumption on $F$. The perturbation in
\eqref{eq:moving-input} needs only a small Sobolev norm.

\paragraph{A possible first singularity.}
The criterion of Dong and Pavlovi\'c~\cite[Theorem 3.4]{DP}
uses finite time integrability with a corresponding increase in
spatial order. Dai~\cite[Theorem 1.1]{Dai} controls low frequencies
up to a solution-dependent dissipation wavenumber. On the plane,
Akridge and Bradshaw~\cite[Theorems 1.2 and 1.3]{AB} analyze the
relative size of low and high frequencies, including a type I
criterion and one using smallness below a moving cutoff. We obtain
a lower bound at every sufficiently large cutoff over a time
interval depending on that cutoff, with no type I hypothesis.
The estimate persists in the trace even if the mass has a jump.

The estimates of Colombo and Haffter on spacetime singular sets
in the plane apply in the ranges $(1+\sqrt{33})/8<\beta<1$
in~\cite[Theorem 1.1]{CH} and $\sqrt{2/3}<\beta<1$
in~\cite[Theorem 1.1]{CH2}. Both lower thresholds exceed $3/4$.
Their results concern Leray--Hopf solutions with the relevant
suitability properties. Our estimates use no continuation of the
classical solution through its first possible singular time.

\paragraph{Quadratic cancellation and the role of diffusion.}
Kiselev and Nazarov~\cite[Section 2]{KN} exploit both quadratic
invariants of inviscid SQG in their energy transfer argument.
A quotient of the mass and the Hamiltonian occurs in the proof
of backward uniqueness for forced critical SQG by Constantin,
Tarfulea and Vicol~\cite[Proposition 5.7 and Appendix C]{CTV}.
We localize both quadratic forms with a common power below the
cutoff. This retains exact cancellation on triples above the cutoff
and permits comparison of the quotients at different scales.

Silvestre~\cite{Sil} proves finite-time breakdown for the inviscid
periodic equation with the same velocity as \eqref{eq:sqg}.
Xu~\cite{Xu} treats the inviscid family with velocity
$J\nabla\Lambda^{\alpha-2}\theta$ of order $\alpha-1$ for
$0<\alpha<1$. In both cases the scalar is transported along
trajectories. Even very weak positive diffusion changes the
amplitude over the duration of a compression. We quantify this
effect for an affine drift in Section~\ref{sec:scaling}.
Blowup for a forced generalized equation with a more singular
velocity and no diffusion~\cite{CDLM} and forced nonuniqueness
for dissipative SQG~\cite{MS} involve different evolution problems.
For the unforced dissipative equation, C\'ordoba and
Mart\'inez-Zoroa~\cite[Theorem 1.1]{CM} exhibit instantaneous
loss in $H^a$ for $1<a<2-\beta$ with initial data in that space
and smoothness at positive times. The endpoint here is at a
strictly positive time after smooth initial data.

The individual couplings and their constraints are described
in~\cite[(17)]{TDS} for a family of active scalars.
Our signed test uses an energy-dependent division of each
coupling and a comparison with the dissipative rate at the
receiving mode. The six frequencies and their amplitude ratios in
Proposition~\ref{prop:net-example} come from the inviscid pump
of Kiselev and Nazarov~\cite[Section~2]{KN}. For these data we
compute the signed rate explicitly and show that its excess over
damping persists for positive time on a global dissipative solution.

\paragraph{Finite Sobolev growth.}
At critical dissipation Guo and Luo~\cite[Theorem~1.1 and
Remark~1.3]{GL} obtain large relative $H^1$ growth on the plane
and torus and discuss the corresponding growth in $H^s$, $s>1$.
For $0<\beta<1$ on the plane, the building blocks of C\'ordoba and
Mart\'inez-Zoroa~\cite[Theorem~4.1]{CM} already give arbitrarily
large finite growth from small initial $H^b$ norm for
$1<b<2-\beta$. The point of Section~\ref{sec:shear} is the
quantitative lower bound in a moving frequency band for a global
nonlinear solution starting from just two fixed conjugate pairs.
We vary their amplitudes while keeping the viscosity and the
supercritical power fixed. The linearization around the decaying
unit shear is related to the one studied in~\cite{LZ}.
The perpendicular low and high waves, and their initial mixed
coefficient, already appear in the lacunary construction of
Misio{\l}ek and Yoneda~\cite[Theorem~2.1 and (2.3)--(2.5)]{MY}
for failure of continuity in time at rough initial data.
Corollary~\ref{cor:shear-waves} retains a single fast pair.
Theorem~\ref{thm:shear-explicit} controls its global evolution.
Proposition~\ref{prop:shear-rise} tests both axial powers of
the monotonicity criterion using a third pair.

\paragraph{Similarity profiles affine in one variable.}
Castro and C\'ordoba~\cite[Section~2]{CC} derived an affine
reduction of inviscid SQG on the plane. In their notation
$\theta=x_2\partial_{x_1}f$ and $\Psi=-x_2\mathcal H f$.
The rotation $(x,y)=(-x_2,x_1)$ gives the orientation used below
for positive half-line vorticity. Theorem~\ref{thm:sheet} concerns
the stationary dissipative problem in this geometry.
For $\Theta(x,y)=x f(y)$ and $\Psi(x,y)=x g(y)$, the transport
is $x(g f'-g'f)$. With $\mathcal H$ of symbol
$-i\operatorname{sgn}\xi$, one has $g'=-\mathcal H f$
at nonzero frequencies. Thus taking $\omega=-f$ gives the
De Gregorio convention $g'=\mathcal H\omega$.
The inviscid real-line blowup of Chen, Hou and Huang~\cite[Theorem~1]{CHH}
has an expanding scale. In the dissipative generalized equation
$\omega_t+a g\omega_y=g'\omega-\nu\Lambda^\beta\omega$,
Chen~\cite[Theorems~1.1 and~1.5]{Chen} proves blowup near
$a=1/2$ for second-order dissipation and global results for certain
$a\le-1$. Our reduction has $a=1$. We study a shrinking scale and
odd $f$ nonnegative for $y>0$, with a specified harmonic extension.
Integrating a comparison of the two extensions gives a strict
fractional dissipation estimate at a maximum of a ratio.
The argument includes profiles of infinite energy, for which the
normalization of the stream is part of the statement.

For the opposite sign, the velocity across the affine lines is
compressive. Theorem~\ref{thm:fisher} uses the Fisher information of
the radial amplitude after division by the distance to the axis.
For the inviscid De Gregorio model, Lei, Liu and
Ren~\cite[Theorem~1.1]{LLR} control a square-root derivative for
compactly supported data of one sign on the line or the circle.
Chen~\cite[Theorem~2]{ChenDG} studies odd periodic vorticity under
weighted derivative assumptions. Sun~\cite[Corollary~1.3 and
Section~5]{Sun} treats periodic odd data with at most one change
of weak sign on a half-period and analyzes the finite part of the
Fisher information. In our real-line reduction the slope is odd
before division by the distance to the axis. The resulting integral
is finite even for a simple zero. Its transport contribution has
a strictly positive Fourier multiplier in logarithmic radius. For
fractional dissipation, convexity of a radial integral in the height of
a harmonic extension gives a second sign. Together the two estimates
give exponential decay in similarity time, including in the presence
of arbitrary additive offsets in the transverse variable.

\paragraph{Odd data on the torus.}
We also record a comparison result that applies to the original
periodic solution before any loss of smoothness.
Proposition~\ref{prop:odd} propagates a signed bound by the first
sine mode on a half period, subject to a pointwise inequality for
the normal velocity. The proof uses the resolvent of the periodic
Laplacian. It is related to the maximum principles for antisymmetric
supersolutions in~\cite{JW}. In particular, the sign conclusion
needs no estimate on the velocity.

\paragraph{Organization.}
Section~\ref{sec:eq} fixes the solution class, the trace and the
scalings. Sections~\ref{sec:transfer} and~\ref{sec:persist} prove
Theorem~\ref{thm:floor}. Section~\ref{sec:ladder} proves
Theorem~\ref{thm:ladder}. Section~\ref{sec:consequences} derives
the norm estimates and describes their extension to the plane.
Section~\ref{sec:jump} tests strong convergence at the terminal time.
Section~\ref{sec:global} proves the global criterion and constructs
the examples. Sections~\ref{sec:short} and~\ref{sec:moving}
give two proofs for rapidly varying data under different hypotheses.
Sections~\ref{sec:profile} and~\ref{sec:fisher} treat
the two orientations of the affine slope.
Section~\ref{sec:odd} gives the half-period comparison.
Section~\ref{sec:directed} keeps the signs of interactions.
Section~\ref{sec:shear} proves the stability and amplification
estimates for a decaying shear.
Section~\ref{sec:formal} states the scope of the
formal proofs. Neither the existence of a finite first singularity
nor global regularity for every datum at one fixed supercritical
power follows from the results below.

%% file: equation.tex
\section{Classical solutions and normalization}\label{sec:eq}

Our Fourier convention is
\[
 a_k=\frac1{(2\pi)^2}\int_{[0,2\pi]^2}\theta(x)e^{-ik\cdot x}\dd x,
 \qquad \theta(x)=\sum_k a_k e^{ik\cdot x}.
\]
The velocity multiplier is $iJk/|k|$. With $p\wedge q=p_1q_2-p_2q_1$
the equations for the coefficients are
\begin{equation}\label{eq:ode}
 \dot a_k=B_k(a,a)-\nu |k|^\beta a_k,\qquad
 B_k(a,b)=\sum_{p+q=k}\frac{p\wedge q}{|p|}a_p b_q .
\end{equation}
Terms with $p=0$ are taken as zero. In particular $B_0=0$.
Integration by parts gives rapid decay of the coefficients,
uniformly on closed intervals of smooth existence. Conversely,
such uniform decay, the conjugacy $a_{-k}=\overline{a_k}$, the
zero mean and \eqref{eq:ode} give a smooth real solution.
Indeed the convolution is absolutely summable with every polynomial
weight, by $|p\wedge q|\le |p||q|$ and
$1+|p+q|\le(1+|p|)(1+|q|)$. The right hand side has uniform rapid
decay. Repeated differentiation of the bilinear formula gives the
same conclusion for every time derivative. Termwise synthesis is
therefore valid, including at a closed endpoint with one-sided
time derivatives. Fourier inversion identifies the two paths.

\subsection{Local existence and continuation}
We recall the estimates to specify exactly which breakdown is being tested.
Let $P_n$ project onto the integer box $|k_1|,|k_2|\le n$ and
project \eqref{eq:ode} onto that box, with initial data $P_n\theta_0$.
This finite system preserves reality and mean zero. Incompressibility
gives the mass identity below, hence each finite system exists globally.
Write
\[
 E_m(a)=\sum r^{2m}|a_k|^2,\qquad
 D_m(a)=\sum r^{2m+\beta}|a_k|^2,\qquad
 g_R(a)=\sum_{0<r\le R}r|a_k|.
\]
For integers $m\ge1$ the commutator estimate
\begin{equation}\label{eq:high}
 E_m'+2\nu D_m\le C_m\sum_k g_{|k|}(a)\,r^{2m}|a_k|^2
\end{equation}
follows from Lemma~\ref{lem:triad} below. It is valid also in
a projected system since the sum is over triples in the box.
Cauchy--Schwarz gives $g_\infty\le C E_3^{1/2}$.
The inequality $E_3'\le C E_3^{3/2}$ yields a common interval
with $E_3$ bounded in terms of its initial value. On this same
interval Gronwall's inequality bounds every $E_m$.

Equation~\eqref{eq:ode} bounds the time derivative of each fixed
coefficient uniformly in $n$. Diagonal compactness gives convergence
of a subsequence uniformly in time for each mode. The higher energy
bounds give uniformly summable tails in every weighted $\ell^1$
norm, so the integrated mode equations pass to the limit.
For two smooth solutions the difference $w$ obeys
\[
 \tfrac12\partial_t\norm{w}_2^2
 \le \norm{\nabla\widetilde\theta}_{\infty}\norm{w}_2^2
\]
by testing the equation for $\theta-\widetilde\theta$ and using the
$L^2$ bound for the velocity operator. This proves uniqueness.
Gluing the local solutions now gives the asserted maximal solution.
If $T$ is finite, even a bounded sequence of $E_5$ values at times
increasing to $T$ would start uniform local intervals extending
past $T$. Thus $E_5(a(t))\to\infty$. This proof also shows why
a bound on a weaker norm must be connected to the continuation
estimate before it can rule out a first failure.

\subsection{Two balances and the trace}
Use the notation
\[
 \M(a)=\sum |a_k|^2,\qquad
 \mathcal H(a)=\sum r^{-1}|a_k|^2,\qquad
 \mathcal E(a)=\M(a)-\mathcal H(a).
\]
Testing by $\theta$ and $\Lambda^{-1}\theta$ gives
\begin{align}
 \M'&=-2\nu\sum r^\beta|a_k|^2, &
 \mathcal H'&=-2\nu\sum r^{\beta-1}|a_k|^2. \label{eq:balances}
\end{align}
For the second equality use $u\cdot\nabla\Lambda^{-1}\theta=0$.
Since $r\ge1$, the excess $\mathcal E$ is nonnegative and
nonincreasing, and $\M(t)\le e^{-2\nu t}\M(0)$.
The scalar satisfies $\norm{\theta(t)}_\infty\le\norm{\theta_0}_\infty$.
For instance,
\[
 \Lambda^\beta f=C_\beta\int_0^\infty
             (f-e^{v\Delta}f)\,\frac{\dd v}{v^{1+\beta/2}},
 \qquad C_\beta^{-1}=\int_0^\infty(1-e^{-v})\,\frac{\dd v}{v^{1+\beta/2}} .
\]
This equality follows on each mode by a change of variables and
then by absolute convergence for smooth $f$. At a spatial maximum
the integrand is nonnegative by positivity and normalization of the
periodized Gaussian. Apply the maximum argument to $\pm\theta-\eps t$
and send $\eps$ to zero.

If $T<\infty$, the inequality $|B_k|\le |k|\M(0)$ follows from
$p\wedge q=p\wedge k$ and Cauchy--Schwarz. Each coefficient therefore
has a limit. Fatou's lemma and approximation by finite sums give
weak $L^2$ convergence to a trace $\theta_T$ with mass at most $\M(0)$.
The same limit is weak star in $L^\infty$ by the uniform scalar bound
and density. Every bounded diagonal weight tending to zero at
infinite frequency gives convergence of its quadratic form, since
the neglected tail is bounded by the supremum of the weight there
times the mass. This applies to $U_N$ for each fixed $N$ and gives
strong convergence in $\dot H^{-1/2}$. It does not justify passing
to the limit in the mass.

\subsection{Scaling and the cost of compression}\label{sec:scaling}
If $\theta$ solves the equation with coefficient one, then
$\nu\theta(\nu t,x)$ solves it with coefficient $\nu$.
Both sides scale by $\nu^2$. The inverse transformation sends any
longer solution back to a longer solution with coefficient one, so
the maximal lifetime changes from $T$ to $T/\nu$. At fixed
coefficient the plane scaling is
\[
 \theta_\lambda(t,x)=\lambda^{\beta-1}\theta(\lambda^\beta t,\lambda x).
\]
On the square torus positive integer $\lambda$ gives a periodic
solution, as follows by applying the multipliers to the dilated
lattice. We do not use arbitrary real dilations as maps of this torus.

To see why a large inviscid stretching factor alone is insufficient,
consider a planar affine incompressible drift $M(t)x$. Let $F'=MF$,
$F(0)=I$, and measure the amplification of $e_1$ by $g(t)=|F(t)e_1|$.
An initial wave with covector $e_2/w$ evolves with covector
$F^{-T}e_2/w$ of length $g(t)/w$, by $\det F=1$. Its amplitude is
multiplied by
\begin{equation}\label{eq:exposure}
 \exp\left(-\nu\int_0^T (g(t)/w)^\beta\dd t\right).
\end{equation}
This follows by substitution in the drift-diffusion equation.
If $(\log g)'\le C m$ throughout $[T-D,T]$ with $m,D>0$, and
$d=w/g(T)$, then the positive exposure in \eqref{eq:exposure} is at least
\[
 \frac{\nu d^{-\beta}}{\beta C m}(1-e^{-\beta C mD}).
\]
For example, $w=\exp(-\sqrt{\ell})$, $\log g(T)\ge c_0\ell$,
$\log m=o(\ell)$, and $\liminf mD>0$ force the exposure to diverge
for every fixed $\beta>0$. These scales are motivated by the strip
construction of~\cite[Sections 1.2 and 2]{Sil}. The calculation
concerns the affine problem. It imposes no bound on the amount
of a new mode that can be generated by the nonlinear equation.
At width $d$ and scalar amplitude $A$ the ratio of the strain
scale $A/d$ to diffusion $\nu d^{-\beta}$ is $Ad^{\beta-1}/\nu$.
Rescaling time alone cannot set the diffusion coefficient to zero.

%% file: transfer.tex
\section{Transfer among three frequencies}\label{sec:transfer}

For a radial weight $W$ of at most polynomial growth write
\[
 E[W]=\sum W(r)|a_k|^2,\qquad
 F[W]=\Re\sum W(r)\overline{a_k} B_k(a,a).
\]
The nonlinear part of $E[W]'$ is $2F[W]$. We use two weights
\begin{equation}\label{eq:pair}
 w_N(r)=\min(r,N)^\gamma,\qquad
 v_N(r)=w_N(r)/\max(r,N).
\end{equation}
Let $Y_N=E[w_N]$, $Z_N=E[v_N]$, $D_N^*=E[r^\beta w_N]$ and
$G_N=E[r^\beta v_N]$. In particular $U_N=NZ_N\le Y_N$, and
$U_N$ is nondecreasing in $N$ at each fixed field.

\begin{lem}\label{lem:triad}
For $N\ge1$, $1\le\gamma\le5$ and $W=w_N,v_N$,
\begin{equation}\label{eq:flux}
 |2F[W]|\le 1024\,g_N E[W].
\end{equation}
For $W(r)=r^{2m}$ one has \eqref{eq:high}, with
$C_m=2^{2m+2}$ for every integer $m\ge1$. For $N\ge2$ the capped
weight $W(r)=(\min(r,N)^5-1)^2$ on $r\ge1$ satisfies
\begin{equation}\label{eq:flux5}
 |2F[W]|\le4096\,g_N E[W].
\end{equation}
\end{lem}
\begin{proof}
Use reality to sum over $k+p+q=0$ and average over the six
permutations. Since the cyclic wedges agree, the symmetrized
coefficient, apart from a factor $1/6$ and an orientation sign, is
the wedge times
\begin{equation}\label{eq:three}
  (W(R)-W(S))(1/S-1/l)
  +(W(l)-W(S))(1/R-1/S),
\end{equation}
where $R\ge S\ge l>0$ are the three lengths. We have $R-S\le l$,
$R\le2S$, and the wedge has magnitude at most $l S$.
For the two weights in \eqref{eq:pair}, if $l>N$ then
\eqref{eq:three} vanishes. Both a constant and a constant multiple
of $1/r$ cancel exactly.

For $l\le N$, let $W_*=\min(W(R),W(S))$.
The absolute logarithmic slope of either weight is at most $\gamma$,
piecewise on the positive axis. Hence
\[
 |W(R)-W(S)|\le ((R/S)^\gamma-1)W_*
           \le (2^\gamma-1)(l/S)W_* .
\]
The last bound is the chord estimate for $(1+x)^\gamma$ on $[0,1]$.
Also $W(l)\le(S/l)W(S)$ since $rW(r)$ is nondecreasing.
After multiplication by the wedge the two terms in \eqref{eq:three}
are bounded respectively by $(2^\gamma-1)l W_*$ and
$l(S/R)W(S)\le 2^\gamma l W_*$.

To sum a bound $A l W_*$, fix the vector with length $l$.
Use
\[
 W_*|a_k a_p|
 \le \tfrac12\big(W(R)|a_k|^2+W(S)|a_p|^2\big)
\]
on the larger pair. For either of the two terms the other large
vector is uniquely determined. The at most six orderings cancel
the factor $1/6$. This proves \eqref{eq:flux} with room to spare.
For $W=r^{2m}$ apply the same calculation without the condition
$l\le N$, retaining $l\le r$ for the large vector being summed.
This gives the asserted $C_m$.

For the capped fifth power, all-high triples again cancel, and
$S=1$ forces $l=1$ and \eqref{eq:three} to vanish.
Otherwise $S\ge\sqrt2$. By monotonicity $W_*=W(S)$.
If $S<N$, then $W(S)\ge S^{10}/2$ and
\[
 W(R)-W(S)\le R^{10}-S^{10}
       \le 1023(l/S)S^{10}.
\]
If $S\ge N$, the difference is zero. The second term after
multiplication by the wedge is at most $l W(S)$.
Thus $A=2047$ works and proves \eqref{eq:flux5}.
\end{proof}

Put $\rho=(4-\gamma)/2>0$, so $\rho+e/2=\beta$.
Cauchy--Schwarz gives
\begin{equation}\label{eq:gradient}
 g_N\le \left(\sum_{0<r\le N}r^{2-\gamma}\right)^{1/2}\sqrt{U_N}
       \le C_\gamma N^\rho\sqrt{U_N}.
\end{equation}
Indeed the lattice shell of maximum coordinate $m$ has $8m$ points
with $r\ge m$. For $\gamma=3$ one may take $C_\gamma=\sqrt8$.
We sometimes use the larger value $64$ to match the formal estimates.

\begin{lem}[Dissipative ordering]\label{lem:order}
If $|2F[w_N]|\le A Y_N$ and $|2F[v_N]|\le A Z_N$ on an interval,
then, wherever $Z_N>0$, the quotient $q_N=Y_N/Z_N$ satisfies
\begin{align}
 q_N'&\le 2A q_N,&
 Z_N'&\ge -(A+2\nu q_N^\beta) Z_N . \label{eq:quot}
\end{align}
For every $L\ge N$ one has
\begin{equation}\label{eq:split}
 D_N^*\ge L^\beta(Y_N-LZ_N).
\end{equation}
\end{lem}
\begin{proof}
With respect to the probability proportional to $w_N |a_k|^2$,
the functions $r^\beta$ and $\max(r,N)^{-1}$ are oppositely
ordered. Integrating the product of their differences over two
independent copies gives $D_N^* Z_N\ge Y_N G_N$. Thus dissipation
contributes a nonpositive term to the quotient derivative.
For the probability proportional to $v_N|a_k|^2$, the mean of
$\max(r,N)$ is $q_N$. Concavity gives $G_N/Z_N\le q_N^\beta$.
Finally for $r\le L$ the summand on the right of \eqref{eq:split}
is nonpositive and for $r>L$ the inequality is termwise.
\end{proof}

If the solution vanishes at an interior time, uniqueness and the
zero solution give a global extension. Thus every quotient used
below under the assumption $T<\infty$ is well defined.

%% file: persistence.tex
\section{From a single observation to the endpoint}\label{sec:persist}

\subsection{A necessary amount of truncated mass}
The first step uses only $Y_N$ and the inequality $U_N\le Y_N$.
It gives information in a time interval separated from $T$.

\begin{lem}\label{lem:one}
For suitable $K\ge1$, $b>0$, a finite first singularity implies
\begin{equation}\label{eq:one}
 K\le \nu N^\beta(T-u)\le2K
 \quad\Longrightarrow\quad Y_N(a(u))>\tfrac12 b N^e
\end{equation}
for $0\le u<T$ and dyadic $N\ge1$.
\end{lem}
\begin{proof}
Write $C=1024 C_\gamma$. Choose $C_1>0$ and $K$ so that
\begin{equation}\label{eq:K}
 (1-2^{-e})C_1>2s\log 2,\qquad
 K>C_1/(1-2^{-\beta}).
\end{equation}
Take $b$ small enough for
\begin{equation}\label{eq:b}
 2KC\sqrt b<\nu\log2,\quad
 2^{\rho+\gamma/2} C\sqrt b\le\nu(1-2^{-e}),\quad
 2^\beta C_5 C_\gamma\sqrt b\le\nu ,
\end{equation}
where $C_5=2^{12}$ is the constant from \eqref{eq:high}.

Suppose $Y_N(u)\le bN^e/2$ at a time in \eqref{eq:one}.
As long as $Y_N\le bN^e$, we have
$Y_N'\le C\sqrt b N^\beta Y_N$ by \eqref{eq:flux} and
\eqref{eq:gradient}. The first inequality in \eqref{eq:b}
prevents a first contact with $bN^e$ before $T$.

Suppose inductively $Y_R\le b R^e$ on $[u_R,T)$.
There $Y_{2R}\le2^\gamma Y_R$, and
\[
 D_{2R}^*\ge R^\beta(Y_{2R}-Y_R).
\]
This follows by equality of the weights below $R$ and their ordering
above $R$. Whenever $Y_{2R}\ge b(2R)^e$, the second inequality
in \eqref{eq:b} gives
\[
 Y_{2R}'\le -\nu(1-2^{-e})R^\beta Y_{2R}.
\]
Its starting ratio to the threshold is at most $2^{\gamma-e}=2^{2s}$.
By \eqref{eq:K}, the bound $Y_{2R}\le b(2R)^e$ holds from
$u_{2R}=u_R+C_1/(\nu R^\beta)$ onward. At equality the derivative
is strictly negative. All these times lie below
\[
 u_\infty=u+\frac{C_1}{\nu N^\beta(1-2^{-\beta})}<T .
\]
Thus on $[u_\infty,T)$, rounding up to the next dyadic cutoff gives
$g_r\le 2^\beta C_\gamma\sqrt b\,r^\beta$ for $r\ge N$.
For $r<N$ the initial mass gives a uniform bound depending on $N$.
Use \eqref{eq:high} with $m=5$ and absorb the high frequencies by
\eqref{eq:b}. Gronwall's inequality bounds $E_5$ up to $T$,
contrary to the continuation argument.
\end{proof}

\subsection{Smoothing with only a bound on the truncated Hamiltonian}
Fix a target $N$ and for $1\le M\le N$ put
\begin{equation}\label{eq:rates}
 \omega_M=M^\rho N^{e/2},\quad A_M=\nu\omega_M,\quad
 \omega_N=N^\beta,\quad B=\eps N^e .
\end{equation}
In particular $\omega_M\ge M^\beta$. Choose $\eps>0$ so that
$C\sqrt\eps\le\nu$. On any interval where $U_M\le B$ the flux rates
in Lemma~\ref{lem:order} are bounded by $A_M$.

\begin{lem}\label{lem:smooth}
On such an interval $[v,v+h/A_M]$ with $h>0$ one has
\begin{equation}\label{eq:smoothing}
 Y_M(v+h/A_M)
 \le C_h\frac{B}{M}\omega_M^{1/\beta},\qquad
 C_h=e^{3h}(2\beta h)^{-1/\beta}.
\end{equation}
\end{lem}
\begin{proof}
For the probability weighted by $w_M|a_k|^2$, Jensen's inequality
for $x^{-\beta}$ applied to $1/\max(r,M)$ yields
\[
 D_M^*/Y_M\ge (Y_M/Z_M)^\beta-M^\beta.
\]
Indeed $\max(r,M)^\beta\le r^\beta+M^\beta$. Thus
\[
 Y_M'\le3A_M Y_M-2\nu(M/B)^\beta Y_M^{1+\beta}.
\]
Multiply the inequality for $Y_M^{-\beta}$ by
$\exp(3\beta A_M(t-v))$ and integrate. Discarding the nonnegative
initial contribution gives \eqref{eq:smoothing}.
\end{proof}

\subsection{A last crossing at each cutoff}
Increase $K$ in \eqref{eq:K} if needed so that
$2K(1-2^{-\rho})\ge1$ and adjust $b$ by \eqref{eq:b}.
Decrease $\eps$ so that $C_1^{\rm sm}\eps<b/2$, where
$C_1^{\rm sm}$ denotes $C_h$ of \eqref{eq:smoothing} at $h=1$.
Take $t$ as in Theorem~\ref{thm:floor}, with $t<T$, and let
\begin{equation}\label{eq:windows}
 J_M=[t-2K/A_M,t].
\end{equation}
Since $e>0$, we can require $N$ so large that
$2K/A_1\le T/2$ and $\M(a(0))\le B$. These conditions are
independent of $t$.

Suppose $U_N(t)<B/Q$ with $Q>1$ to be fixed. The same strict
inequality holds at $t$ for every $M\le N$. We claim by induction
over dyadic $M\le N$ that $U_M\le B$ throughout $J_M$.
This holds for $M=1$ by the mass bound. If it fails at $M=2P$,
let $v$ be the last point of $J_M$ with $U_M(v)=B$.
Then $U_M\le B$ on $[v,t]$. Since $A_M=2^\rho A_P$,
$[v-1/A_P,v]\subset J_P$. Lemma~\ref{lem:smooth} at $P$ gives
\[
 Y_M(v)\le 2^\gamma Y_P(v)
 \le 2^{\gamma+1} C_1^{\rm sm}\,\omega_M^{1/\beta} Z_M(v).
\]
Set $C_*=2^{\gamma+1}C_1^{\rm sm}$. Lemma~\ref{lem:order}
on $[v,t]$ implies
\[
 q_M\le C_*\omega_M^{1/\beta}e^{4K},\qquad
 Z_M(t)\ge Z_M(v)\exp\big(-2K(1+2C_*^\beta e^{4K\beta})\big).
\]
Taking $Q$ to be the reciprocal of this exponential contradicts
$U_M(t)<B/Q$. The induction is complete.

Finally put $u=t-K/A_N$. The interval $[u-1/A_N,u]$ lies in
$J_N$. By \eqref{eq:smoothing},
$Y_N(u)\le C_1^{\rm sm} B<bN^e/2$, whereas
$K\le\nu N^\beta(T-u)\le2K$. This contradicts Lemma~\ref{lem:one}.
We obtain \eqref{eq:main} with $c=\eps/Q$ for regular times.
Passing to $T$ at each fixed cutoff proves the same inequality
on the weak trace by Section~\ref{sec:eq}.

\subsection{Explicit constants for the cubic cutoff}
For $3/4\le\beta\le1$ and $\gamma=3$ we have
$\rho=1/2$, $e\ge1/2$. Take $C_\gamma=64$, $C_1=32$,
$K=256$, $b=(\nu/2^{32})^2$ and $\eps=b/128$.
Direct substitution gives \eqref{eq:K} and \eqref{eq:b}, using
$2^e,2^\beta\ge4/3$. To obtain exactly \eqref{eq:constants}
use the following version of Lemma~\ref{lem:smooth} with $h=1$.
Put $R_M=(4\omega_M)^{1/\beta}$. On an interval starting at $v$
with $U_M\le B$, set $x=A_M(t-v)\in[0,1]$. Then
\[
 x^2Y_M(t)\le 2R_M B/M.
\]
At a first contact $x>0$ set $L=R_M/x^2$.
We have $L\ge M$, $Y_M\ge2LZ_M$ and $L^\beta\ge4\omega_M/x$.
By \eqref{eq:split} the derivative of $x^2Y_M$ is at most
$(2A_M/x+A_M-\nu L^\beta)x^2Y_M<0$, a contradiction.
At a last crossing in the induction this gives
$q_M(v)\le32R_M$. Hence $q_M^\beta$ on the remaining interval is
at most $128\omega_M \exp(1024)$, and one may take
$Q=\exp(512+131072\exp(1024))$. In the final step $R_N\le16N$,
so $Y_N(u)\le32 B<bN^e/2$. This proves the stated constants.

%% file: ladder.tex
\section{Successive contacts at smaller cutoffs}\label{sec:ladder}

We prove Theorem~\ref{thm:ladder} on the torus. In this section alone
take $\gamma=5$ in \eqref{eq:pair}, so $Z_M=H_M$. We use
Lemma~\ref{lem:triad} but replace \eqref{eq:gradient} by a sum of
estimates on individual shells. Write $C$ for absolute constants
and $C_\beta$ for constants that can also depend on $\beta$.
These constants need not be the same at different occurrences.

\subsection{A forward estimate}
Fix $N=2^J$, put $P=\nu N^\beta$ and set
\[
 L=4+\frac{16}{1-2^{-\beta}} .
\]
We first show that the following bounds on an interval
$[u_0,T)$ of length at least $L/P$ are impossible if
$T<\infty$ and $\kappa>0$ is sufficiently small in terms of $\beta$.
\begin{equation}\label{eq:one-window}
 H_N\le\kappa^2 P^2,\qquad g_N\le\kappa P .
\end{equation}
Here and below all times in a forward estimate are nonnegative.
On a shell $M/2<r\le M$ Cauchy--Schwarz gives
\begin{equation}\label{eq:band}
 g_M-g_{M/2}\le C\sqrt{H_M}\le C\sqrt{Y_M/M}.
\end{equation}
The squared constant is bounded by $\sum_{M/2<r\le M}M/r^3$.
For $M=1$ we have $g_{M/2}=0$.

Suppose \eqref{eq:one-window} holds and $1024\kappa\le1$.
The proof of Lemma~\ref{lem:smooth} applies at $N$ with
$A_N=P$, $B=N\kappa^2P^2$ and $h=1$. Thus, for
$C_0=e^3(2\beta)^{-1/\beta}$, we have
\[
  Y_N\le C_0\kappa^2\nu^2 N^{1+2\beta}
   \quad\text{from }u_N=u_0+P^{-1}\text{ onward}.
\]
Inductively suppose this last estimate holds with $N$ replaced
by all dyadic $M$ from $N$ to $R$, on $[u_R,T)$.
Since $Y_{2R}\le32Y_R$, \eqref{eq:band} gives
$g_{2R}\le C_\beta\kappa\nu R^\beta$ there by geometric summation,
including the known bound on $g_N$. Whenever
$Y_{2R}\ge C_0\kappa^2\nu^2(2R)^{1+2\beta}$, we have
\[
 D_{2R}^*\ge R^\beta(Y_{2R}-Y_R)\ge R^\beta Y_{2R}/2 .
\]
Consequently $Y_{2R}'\le-\nu R^\beta Y_{2R}/2$ after reducing
$\kappa$. The starting ratio to the threshold is at most $16$.
Thus $u_{2R}=u_R+8/(\nu R^\beta)$ suffices. All these times stay
below a common time strictly less than $T$ by the choice of $L$.
At later times $g_r\le C_\beta\kappa\nu r^\beta$ for $r\ge N$.
Decreasing $\kappa$ once more, \eqref{eq:high} with $m=5$
contradicts breakdown exactly as in Lemma~\ref{lem:one}.

\subsection{Two moments and their compactly supported difference}
Fix an observation $t<T$ in the range of \eqref{eq:ladder} and
use the coordinate $z=P(t-u)$ on the given smooth solution.
For $0\le i\le J$ write
\[
 h_i(z)=\frac{H_{M_i}(a(u))}{P^2},\quad
 y_i(z)=\frac{Y_{M_i}(a(u))}{NP^2},\quad
 Q_i=y_i/h_i,\quad A_i=\frac{1024 g_{M_i}(a(u))}{P}.
\]
A prime in the rest of this proof denotes differentiation in $z$.
By Lemma~\ref{lem:order}, the sign of dissipation and
\eqref{eq:band},
\begin{equation}\label{eq:rev}
 -A_i h_i\le h_i'\le(A_i+2Q_i^\beta)h_i,\quad
 Q_i'\ge-2A_iQ_i,\quad A_i\le C\sum_{j=i}^J\sqrt{h_j}.
\end{equation}
Also, by the same Jensen estimate as in Lemma~\ref{lem:smooth},
\[
 y_i'\ge 2y_i^{1+\beta}h_i^{-\beta}-(A_i+2\cdot2^{-\beta i})y_i.
\]
It follows by integrating the inequality for $y_i^{-\beta}$ that
\begin{equation}\label{eq:unit}
 h_i\le B,\quad A_i\le1\quad\text{on }[v,v+1]
      \quad\Longrightarrow\quad y_i(v)\le C_0 B .
\end{equation}

Put $D_i=h_{i+1}-h_i/32$ for $i<J$. The ratio of the weights in
$h_{i+1}$ and $h_i$ is $2$ for $r\le M_i/2$, is
$(M_i/r)^6/32$ for $M_i/2<r<M_i$, and is $1/32$ above that.
Thus $D_i\ge0$, and the difference vanishes termwise on $r\ge M_i$.
In particular
\begin{equation}\label{eq:compact-difference}
 D_i'\le 2^{1-\beta i}D_i+A_i(h_{i+1}+h_i/32),\qquad
 y_{i+1}\ge y_i/32 .
\end{equation}
For the first inequality bound the two fluxes separately by
\eqref{eq:flux} and use $A_{i+1}\le A_i$. The dissipative terms
are combined \emph{before} taking an upper bound. This is where
compact support of the difference is needed.

\subsection{Choosing thresholds from one observation}
Suppose, to the contrary, that
\begin{equation}\label{eq:smallobs}
 \sum_{i=0}^J(1+i)\sqrt{h_i(0)}<\eps .
\end{equation}
We choose $0<\eps<\delta^2<1$ sufficiently small in terms of
$\beta$, first fixing $\delta$ and then $\eps$. Set
\[
 B_i=\sum_{j=0}^J2^{-|i-j|}
   \left(\frac{\delta^2}{(1+j)^4}+
               \frac{\sqrt{h_j(0)}}{1+j}\right).
\]
Comparison term by term, followed by geometric summation, gives
\begin{align}
 \tfrac12 B_i\le B_{i+1}\le2B_i,\quad
 \sum_{i=0}^J h_i(0)/B_i\le\eps,\quad
 \sum_{i=0}^J(1+i)^2 B_i\le C\delta^2 .
 \label{eq:env}
\end{align}
Indeed the middle bound uses the $j=i$ term, and the last uses
$1+i\le(1+j)(1+|i-j|)$. We take $J$ large enough that
\[
 L+J+1<PT/2,\qquad \M(a(0))/P^2<\delta^2/(J+1)^4 .
\]
These choices work uniformly for the allowed $t$. The interval
$[0,L+J+1]$ in $z$ is available. Moreover, $h_J<B_J$ throughout
it since $M_J=1$ and $H_1$ is bounded by mass.

At stage zero monitor all $h_i$, starting at $z=0$. Stop this stage
at the first equality $h_i=B_i$, or at $L$ if earlier. Start stage
$m\ge1$ only if the previous stage ended in equality for its first
index $m-1$ alone. Starting at that same time, monitor $i\ge m$
up to the first equality or for one unit of $z$, whichever comes
first. In particular stage $m$ ends no later than $L+m$.
We shall exclude all terminations of the procedure except successive
equalities at the first indices.

For any initial portion of this procedure, including part of an
unfinished stage, let $D_i^\#$ denote the maximum of $D_i$ over the
times when \emph{both} $i$ and $i+1$ have been monitored. This
interval starts at zero. Once $i$ is dropped, keep that maximum
fixed. Set
\[
 E=\sum_{i<J}D_i^\#/B_i,\qquad
 P_m=\sup_{\text{stage }m} A_m ,
\]
where in $P_m$ we use only the portion under consideration. For
unreached stages put $P_m=0$. At every time of stage $m$,
\[
 h_i\le 32^{-(i-m)}B_m+
      \sum_{k=m}^{i-1}32^{-(i-1-k)}D_k^\#,\qquad i\ge m .
\]
After division by $B_i$, \eqref{eq:env} bounds the resulting
geometric ratio by $1/16$, hence
$\sum_{i\ge m}h_i/B_i\le C(1+E)$. Taking square roots in the
original estimate and summing in $i$ gives
\[
 P_m\le C\left(\sqrt{B_m}+\sum_{m\le k<J}\sqrt{D_k^\#}\right).
\]
On summing in $m$ and applying Cauchy--Schwarz twice, we obtain
\begin{equation}\label{eq:sum-rates}
 \sum_m P_m\le C\delta(1+\sqrt E).
\end{equation}
In fact $\sum_m\sqrt{B_m}\le C\delta$ and
$\sum_{k<J}(1+k)\sqrt{D_k^\#}\le
(\sum_k(1+k)^2 B_k)^{1/2}\sqrt E$.

Integrate \eqref{eq:compact-difference} up to each monitored
endpoint. The exponential factor is bounded by
$\exp(2\sup_{i\ge0}2^{-\beta i}(L+i))$. The initial terms have
sum at most $2\eps$ after division by $B_i$, by \eqref{eq:env}.
At a time of stage $m$ the remaining sum in the integrand is bounded by
\[
 \sum_{m\le i<J} A_i\frac{h_{i+1}+h_i/32}{B_i}
     \le C P_m\sum_{i\ge m}\frac{h_i}{B_i}
     \le C P_m(1+E).
\]
All terms on the left are nonnegative, so this bound applies also
when taking the individual running maxima. It follows that
\begin{equation}\label{eq:bootstrap}
 E\le C_\beta\big(\eps+(1+E)\sum_m P_m\big)
   \le C_\beta\big(\eps+\delta(1+E)(1+\sqrt E)\big).
\end{equation}
The factor $L$ for stage zero is included in $C_\beta$.
The finite sum of running maxima is continuous through every
change of stage. Since it starts at most at $2\eps$, the first
contact argument in \eqref{eq:bootstrap} keeps it below any
prescribed small positive constant by reducing $\delta,\eps$.
In particular take them small enough that
\begin{equation}\label{eq:loss}
 E<1/128,\qquad 32E+2\sum_m P_m<\log 2,\qquad \sum_m P_m<1 .
\end{equation}

\subsection{The order of contacts}
At any time of stage $m$, each $i>m$ satisfies
$h_i\le (1/32+E)B_{i-1}<B_i$. Thus equality can occur only at $m$.
If no equality occurred in stage zero, all bounds $h_i\le B_i$
would hold on $[0,L]$. They would also hold from $t$ forward up to
$T$. Indeed, while these bounds hold, $A_i\le C\delta$ by
\eqref{eq:rev} and \eqref{eq:env}. The lower inequality for $h_i'$
then prevents a first equality in the negative $z$ direction since
$h_i(0)\le\eps B_i$ and $P(T-t)\le1$. Thus
\eqref{eq:one-window} holds on $[t-L/P,T)$ with $\kappa=C\delta$,
a contradiction.

At the first equality $v_0\le L$, the estimate
$Q_0(z)\le e^{2L}Q_0(v_0)$ holds for $0\le z\le v_0$.
Fix $R=128C_0$. If $Q_0(v_0)\le2R$, \eqref{eq:rev} would imply
\[
 B_0=h_0(v_0)\le \eps B_0\exp\big(L(1+2(2Re^{2L})^\beta)\big).
\]
Take $\eps$ small enough to exclude this. Only this first step
uses smallness to force a large quotient.

Suppose stage $m<J$ has ended at $v_m$ with $Q_m(v_m)>R$.
At the start of the next stage \eqref{eq:compact-difference} gives
\[
 y_{m+1}(v_m)\ge B_m Q_m(v_m)/32,\qquad
 Q_{m+1}(v_m)\ge \frac{Q_m(v_m)}{1+32D_m^\#/B_m}.
\]
If the stage lasted a unit with no contact, \eqref{eq:unit} would
give $y_{m+1}(v_m)\le C_0 B_{m+1}\le2C_0 B_m$, which is impossible.
At the next contact $v_{m+1}$ we have
\[
 Q_{m+1}(v_{m+1})\ge Q_m(v_m)
       \exp(-32D_m^\#/B_m-2P_{m+1}).
\]
The combined loss is less than a factor of two by \eqref{eq:loss}.
This forces successive contacts through index $J$, contradicting
the mass bound there. Thus \eqref{eq:smallobs} fails. For each
fixed $J$ all the moments $H_{M_i}$ pass to the trace by their
decaying weights, proving \eqref{eq:ladder} also at $T$.

\subsection{Shell weights and strictness}
For $0\le j\le J$ let $b_j^2=\sum_{M_j/2<r\le M_j}r^4|a_k|^2$
and put $b_*^2=N^5\sum_{r>N}r^{-1}|a_k|^2$. The relative weight
in $H_{M_i}$ on shell $j$ is bounded by $32\,2^{-|i-j|}$, since
it is $r/M_i$ below $M_i$ and $(M_i/r)^5$ above $M_i$.
The far tail contributes exactly $2^{-5i}b_*^2$. Taking square
roots and summing geometric series yields
\begin{equation}\label{eq:rough}
 \sum_{i=0}^J(1+i)\sqrt{H_{M_i}}
   \le C\Big(b_*+\sum_{j=0}^J(1+j)b_j\Big).
\end{equation}
Cauchy--Schwarz gives a lower bound for
$b_*^2+\sum_j w_j b_j^2$ with any positive weights for which
$\sum_{j\ge0}(1+j)^2/w_j<\infty$, the constant depending on this
sum and $\beta$. Taking $w_j=(1+j)^{3+\alpha}$ proves
\eqref{eq:logfloor} and completes the proof of
Theorem~\ref{thm:ladder}. The choice
$w_j=(1+j)^3\log(2+j)^{1+\alpha}$ also works.

A useful consequence for a single, possibly varying, witness index is
\begin{equation}\label{eq:max-ladder}
 \max_{0\le i\le J}(16+i)^{10} H_{M_i}(a(t))
       \ge c_\beta'\nu^2 N^{2\beta} .
\end{equation}
It also follows immediately from \eqref{eq:ladder} by summability
of $(1+i)/(16+i)^5$. The same relative weight calculation gives
the version of \eqref{eq:logfloor} with exponent ten from
\eqref{eq:max-ladder}, since $(16+i)/(1+j)\le16(1+|i-j|)$.

We give an example separating even this last bound from the
collection of all the fixed powers in Theorem~\ref{thm:floor}.
Take $\beta=3/4$ and a real, mean-zero spectrum supported on
$(\pm 2^{13x},0)$ for $x=1,2,4,8,\ldots$, with total squared mass
$2^{-22x}x^{-12}$ on each pair, shared equally and with positive
coefficients. This is an absolutely summable spectrum.
Write $N=2^J$, $\gamma=4-\sigma$ with $0<\sigma<3/2$.
For $13x\le J\le26x$, the pairs at $x$ and $2x$ give
\[
 N^{-e}U_N\ge
 x^{-12}2^{(21/2)x-(3/2-\sigma)(J-13x)}
 +(2x)^{-12}2^{21x-(7/2)(26x-J)} .
\]
The larger exponent is bounded below by a positive multiple of
$x$ depending on $\sigma$. Indeed for $J\le20x+\sigma x$ the
first exponent is at least $(11/2)\sigma x$, and for larger $J$
the second is at least $(7/2)\sigma x$. Thus every fixed power
even gives $N^{-e}U_N\to\infty$.

In contrast, take $J=20x$. After division by $N^{3/2}$, the
two parts of the left side of \eqref{eq:logfloor} with exponent
ten are
\[
 \sum_{y\le x} \frac{2^{-30(x-y)}(1+20x-13y)^{10}}{y^{12}},
 \qquad
 \sum_{y\ge2x}\frac{2^{-35(y-2x)}}{y^{12}},
 \qquad y=1,2,4,\ldots .
\]
The first is $O(x^{-2})$ by separating $y=x$ from $y\le x/2$,
and the second is $O(x^{-12})$. Both tend to zero. Hence the
spectrum cannot be a singular terminal trace. This comparison
is solely between the observation inequalities.

%% file: consequences.tex
\section{Counting scales and weakening the endpoint norm}\label{sec:consequences}

Set $z_j=2^{-ej}U_{2^j}$. For $r=2^x$ its weight divided by
$r^{2s}$ is exactly
\begin{equation}\label{eq:kernel}
 K_j(x)=
 \begin{cases}
  2^{-e(j-x)},&x\le j,\\
  2^{-(2s+1)(x-j)},&x>j .
 \end{cases}
\end{equation}
In particular $z_j\le C\sum_i 2^{-\delta|i-j|}d_i^2$ for
$\delta=\min(e,2s+1)>0$. For every $q>0$ this implies
\begin{equation}\label{eq:convolution}
 \sum_j z_j^{q/2}\le C_q\sum_i d_i^q .
\end{equation}
For $q\ge2$ use Young's inequality for sequences. For $q<2$ raise
the summands separately to the power $q/2$ and sum the resulting
geometric series.

\begin{proof}[Proof of Corollary~\ref{cor:growth}]
Take any large integer $m$ with $\nu2^{\beta m}(T-t)\le K$,
including $t=T$, and assume $t\ge T/2$. For
$j\le m/(2(2s+1))$ the contribution of $r\ge2^m$ to $z_j$ is at most
\[
 2^{(2s+1)j-m}\M(a(0))\le 2^{-m/2}\M(a(0)).
\]
For all large $m$ the field truncated to $r<2^m$ therefore gives
$z_j\ge c/2$ at each such $j$ above the entry index in
Theorem~\ref{thm:floor}. Apply \eqref{eq:convolution} to this
truncation. With $c_q>0$ and $m_0$ independent of $t$ we get
\begin{equation}\label{eq:linear}
 \sum_{i<m}d_i(a(t))^q\ge c_q m
 \quad(m\ge m_0,\ \nu2^{\beta m}(T-t)\le K).
\end{equation}
Taking the largest allowed $m$ gives \eqref{eq:qrate}.
For decreasing nonnegative $b_i$ write the weighted sum through
$m-1$ as $b_{m-1}$ times the unweighted partial sum plus the
partial sums of lengths $n<m$ multiplied by $b_{n-1}-b_n$.
Discard lengths less than $m_0$ and apply \eqref{eq:linear}.
The result is at least $c_q\sum_{i=m_0}^{m-1}b_i$.
For any requested lower bound we can now fix $m$ and take $t$
sufficiently late. Increasing the observation cutoff preserves the
bound. This proves both statements in \eqref{eq:weighted}.
At $T$ the condition $d_i\to0$ contradicts \eqref{eq:linear}
by Ces\`aro averaging.
\end{proof}

\begin{prop}[Two explicit rates]\label{prop:rates}
With $3/4\le\beta<1$, $\gamma=3$ and $c$ as in
\eqref{eq:constants}, for all sufficiently late regular times of
a solution with $T<\infty$ one has
\begin{align}
 \sum r^{2s}|a_k(t)|^2
  &\ge \frac{c}{64\log2}\log\frac1{T-t},\label{eq:log}\\
 \sum \frac{r^{2s}}{1+\log(1+r)}|a_k(t)|^2
  &\ge \frac{c}{37}\log\log\frac1{T-t}.\label{eq:loglog}
\end{align}
\end{prop}
\begin{proof}
Here $e\ge1/2$ and $2s+1\ge3$. At $i=\lfloor x\rfloor$,
sum \eqref{eq:kernel} over $j\le i$ and $j>i$ separately.
The two geometric sums give $\sum_j K_j(x)\le5$.
Also $1+\log(1+r)\le i+3$. For $j\le i$ the ratio
$(i+3)/(j+1)$ is at most $3+i-j$ and for $j>i$ it is at most $2$.
Consequently
\[
 (1+\log(1+r))\sum_j K_j(x)/(j+1)
 \le\sum_{l\ge0}(3+l)2^{-3l}+2\sum_{l\ge0}2^{-l/2}<16 .
\]
Sum the lower bound $z_j\ge c$ from the entry index through
$\lfloor\log_2(K/(\nu(T-t)))/\beta\rfloor$, first with unit weight
and then with weight $1/(j+1)$. For late times the number of terms
is at least $\log(1/(T-t))/(2\log2)$ and the harmonic sum is at
least $\tfrac12\log\log(1/(T-t))$. The two upper bounds above give
even the constants $10$ and $32$ in place of $64$ and $37$.
\end{proof}

The logarithmic weakening changes the space of admissible traces.
For instance the real series with coefficients
$2^{-si}/\sqrt{i+1}$ at each of $(\pm2^i,0)$ and zero elsewhere
has finite weakened squared norm and infinite critical squared norm.
Conversely, the coefficients $2^{-si}$ at the same pairs have
finite mass and give a uniform lower bound on $z_i$. Thus a
bounded critical $\ell^\infty$ shell norm is compatible with the
spectral obstruction. These are tests of the inequalities alone.

\subsection{How many cutoffs can one shell account for?}

A refinement counts only the shells above a fixed positive threshold.
Take $\gamma=4-\beta$, let $c$ be the corresponding constant in
Theorem~\ref{thm:floor}, and set
\[
 \eta=\frac{c}{16}(1-2^{-\beta/2}),\qquad
 L(x)=\begin{cases}
 0,&0\le x<\eta,\\
 1+2\log(x/\eta)/\log(2^{\beta/2}),&x\ge\eta .
 \end{cases}
\]
\begin{prop}\label{prop:cover}
Suppose $T<\infty$. There is an integer $j_0$ such that for
$t\in[T/2,T]$, $J\in\N$ and any finite set $S$ of integers
$j\ge j_0$ satisfying $5j\le J$ and
$\nu 2^{\beta j}(T-t)\le K$, one has
\[
 \sum_{i<J} b_i L(d_i(a(t))^2)\ge\sum_{j\in S} b_{5j}
\]
for every nonnegative nonincreasing $(b_i)$. If
$\sup_i d_i(a(T))<\infty$, then the indices where
$d_i(a(T))^2\ge\eta$ have bounded gaps.
\end{prop}

\begin{proof}
The contribution from $r\ge2^{5j}$ to $z_j$ is bounded by
$2^{-2\beta j}\M(a(0))$, hence by $c/2$ after increasing $j_0$.
From \eqref{eq:kernel}, the other part is at most
$2\sum_{i<5j}2^{-\beta |i-j|}d_i^2$. Some $i<5j$ must satisfy
\[
    2^{-\beta |i-j|/2}d_i^2\ge\eta .
\]
Otherwise this last sum, including its factor two, is at most
$4\eta/(1-2^{-\beta/2})=c/4$, a contradiction.
Choose one such $i$ for every $j\in S$. We have $b_{5j}\le b_i$
and each $i$ can be chosen at most $L(d_i^2)$ times by solving
the displayed inequality for $|i-j|$. This proves the weighted
estimate. For a bounded sequence $(d_i)$ the same distance is
uniformly bounded at every sufficiently large terminal index $j$.
\end{proof}

Thus even the weight $L(d_i^2)$, which grows only logarithmically
for large critical energies, must accumulate at least linearly
in the length of a terminal prefix. This is stronger than counting
with a fixed positive power of $d_i$.

\subsection{The plane}
The analytic assertions \eqref{eq:main}, \eqref{eq:qrate} and
\eqref{eq:weighted} also hold on $\R^2$ for initially Schwartz
solutions, with constants adjusted for the Fourier convention.
Use the unitary transform, replace the sums by integrals, and
restrict the definition of $d_i$ to $i\ge0$. The conclusion concerns
the maximal solution smooth in every $H^m$ on compact time intervals.
Here are the details that change. Frequency zero has measure zero,
and the velocity multiplier is bounded away from this null set.
In \eqref{eq:gradient} the squared lattice factor becomes
$2\pi N^{4-\gamma}/(4-\gamma)$. The low-frequency part of $z_j$
below one is at most $2^{-e j}\M(a(0))$, which may be absorbed
by increasing the entry index. For $M=1$ the bound $U_1\le\M$ is
unchanged. The triad identities follow by changes of variables
with Jacobian of absolute value one. Only the mass identity is
needed globally at low frequencies.

For clarity, the local $H^m$ argument on the plane uses Fourier
projections to balls. On each ball the projected vector field is
locally Lipschitz on $L^2$ by Cauchy--Schwarz, and preserves the
mass inequality. The uniform estimates above apply with
$\M+E_3$ in the bound on $g_\infty$. To see strong convergence,
write the projected solutions as solutions of the full equation
with the discarded nonlinear tail as forcing. Uniform bounds in
all $H^m$ give an $O(n^{-1})$ error in $L^2$ for cutoff $n$,
by the product rule and Sobolev embedding. The difference estimate
from Section~\ref{sec:eq} gives a Cauchy sequence in $C_tL^2$.
Interpolation supplies convergence in each fixed $H^m$, hence the
same local and continuation conclusions.

Finally a decaying frequency multiplier need not be compact on
$L^2(\R^2)$. Instead, $|B(\xi)|\le C|\xi|\M(0)$ shows that on every
fixed frequency ball the Fourier path is Lipschitz in $L^2$.
The limits on successive balls agree and have total squared norm at
most $\M(0)$. This proves weak convergence and allows passage in
$U_N$ by its uniform tail bound. This plane extension is analytic.
The formal development uses the torus.

%% file: jump.tex
\section{Can mass be lost at the terminal time?}\label{sec:jump}

This section is independent of Theorem~\ref{thm:floor}. We work on
the torus and assume only a smooth solution on $[0,T)$ with $T$
positive and finite. Write $b=\theta_T$ in physical space.
By weak convergence a failure of strong $L^2$ convergence is
equivalent to a positive gap
\begin{equation}\label{eq:jump}
 \lim_{t\uparrow T}\norm{\theta(t)}_2-\norm b_2>0 .
\end{equation}
This question concerns the endpoint of the classical path. Energy
equality criteria for weak solutions, for instance
\cite[Theorem 1.3]{Dai}, can instead use spacetime hypotheses.

\begin{prop}[Trace tests for strong convergence]\label{prop:jump}
Set $p=2+1/\beta$ and $\sigma=(1-\beta)/(1+2\beta)$.
Either of the following conditions on $b$ suffices for strong
$L^2$ convergence as $t\uparrow T$.
\begin{enumerate}
\item For some $0\le\alpha\le1-\beta$ with $b\in C^\alpha$
(use $L^\infty$ at $\alpha=0$), put $d=1-\alpha$ and
$X_N=\sum_{r>N}|\wh b(k)|^2/r$. Assume
\begin{equation}\label{eq:jump-test}
 \sum_{N\ {\rm dyadic}} (1+N^{d/\beta}X_N)^{-\beta}=\infty .
\end{equation}
\item For a smooth dyadic decomposition $(\Delta_j)$, assume
\begin{equation}\label{eq:jump-avg}
 \liminf_{m\to\infty}
 \frac{\sum_{j=0}^m 2^{\sigma p j}\norm{\Delta_j b}_p^p}
      {m^{1+1/\beta}}<\infty .
\end{equation}
\end{enumerate}
In particular $B^{(1-\beta)/(2\beta)}_{2,\infty}$ suffices,
as does the bound
$\sup_j 2^{\sigma j}\norm{\Delta_j b}_{L^{p,\infty}}<\infty$
with weak $L^p$ on each block. For $\beta=3/4$ these give respectively
the index $1/6$ and the pair $(\sigma,p)=(1/10,10/3)$.
\end{prop}

\subsection{A short comparison interval}
Choose a real radial cutoff $\chi$ equal to one on the unit ball,
vanishing outside the ball of radius two, with $0\le\chi\le1$.
Use $S_L=\chi(D/L)$ in multiplier notation and
$\Delta_j=S_{2^j}-S_{2^{j-1}}$ for $j\ge0$.
These blocks sum to the identity on mean-zero periodic functions.
With $\operatorname{dist}$ the torus distance, define
\[
 P_{j,a}f(x)=\sup_y
 \frac{|f(y)|}{(1+2^j\operatorname{dist}(x,y))^a},\quad
 D_j f=2^jP_{j,a}\Delta_jf,\quad
 \mathcal G(f)=\Big\|\sum_{j\ge0}D_j f\Big\|_\infty ,
 \qquad a=7/4 .
\]
Here $D_j$ in this section acts on a function and is unrelated to
the dissipative sums of Section~\ref{sec:eq}.

\begin{lem}\label{lem:flex}
Let $K$ run through a geometric sequence tending to infinity.
Suppose $g_K$ are smooth real mean-zero functions converging to $b$
in $L^2$ with $\mathcal G(g_K)\le C K$. If \eqref{eq:jump} holds,
then with $Z_K^*=\norm{b-g_K}_{\dot H^{-1/2}}^2$,
\begin{equation}\label{eq:flex}
 \sum_K (1+K^{1/\beta}Z_K^*)^{-\beta}<\infty .
\end{equation}
\end{lem}

\begin{proof}
Set $\tau=T-t$, $L=K^{1/\beta}$, and introduce the comparison
\begin{equation}\label{eq:compare}
 h_\tau=u_h\cdot\nabla h+\nu\Lambda^\beta S_L h,\qquad h(0)=g_K,
 \qquad u_h=J\nabla\Lambda^{-1}h .
\end{equation}
The growing multiplier has finite frequency support and norm at
most $2^\beta\nu K$ on $L^2$. For fixed $K$ the ordinary smooth
local construction of Section~\ref{sec:eq} applies by adding a
bounded linear term. We will use a common $c_0>0$ such that
for $0\le\tau\le c_0/K$,
\begin{equation}\label{eq:short}
 \mathcal G(h)\le C'K,\quad
 \norm{\nabla h}_\infty+\norm{\nabla u_h}_\infty\lesssim\mathcal G(h),
 \quad \norm h_2\le e^{2^\beta\nu K\tau}\norm{g_K}_2 .
\end{equation}

We detail the uniform estimate. The periodic kernels of a smooth
annular multiplier at scale $2^j$ have bounded $L^1$ norm with
weight $(1+2^j\operatorname{dist}(x,0))^a$. This follows by
periodizing the rescaled Schwartz kernel. A derivative costs a
factor $2^j$, and the velocity multiplier on the annulus costs a
constant. The triangle inequality for distance shows that convolution
with any such kernel is bounded under $P_{j,a}$ with the same
weighted kernel norm. These facts give the middle bound in
\eqref{eq:short}. The last bound follows by testing with $h$.

Let $G=\mathcal G(h)$, $h_m=\Delta_m h$, $u_i=\Delta_i u_h$ and
$R_j=[\Delta_j,u_h\cdot\nabla]h$. We claim
\begin{equation}\label{eq:comm-loc}
 \sup_x\sum_j 2^j P_{j,a}R_j(x)\lesssim G^2 .
\end{equation}
Split the velocities at $i=j-M$ for a fixed sufficiently large
integer $M$. The low part couples only to $|m-j|\le C$.
Its difference across the kernel of $\Delta_j$ is bounded by
$C G$ times the distance. This gains $2^{-j}$ in the kernel
integral, so its contribution at $j$ is bounded by
$C G\sum_{|m-j|\le C}D_m h(x)$.
For $i\ge j-M$ the unprojected term costs $CG D_j h(x)$
because $\sum_{i\ge j-M}\norm{u_i}_\infty\le C2^{-j}G$.
In the projected term with $|i-j|\le M$, use
$\norm{\nabla h}_\infty\le CG$ and
$P_{j,a}u_i\le C2^{-i}D_i h$.
For $i>j+M$ only $|m-i|\le C$ occur. Move the derivative to
the output by incompressibility. Use $\norm{h_m}_\infty\le C2^{-i}G$
and $P_{j,a}u_i\le C2^{a(i-j)}2^{-i}D_i h$.
The bound per pair is $CG\,2^{-(2-a)(i-j)}D_i h(x)$.
Its geometric sum proves \eqref{eq:comm-loc}.

The band multiplier for $\Lambda^\beta S_L$ has rescaled derivatives
bounded by $C 2^{\beta j}$ and vanishes when $2^j>4L$.
It contributes at most $C\nu K G$ in the same estimate.
Transport the block equation along the flow of $-u_h$.
Both the flow and its inverse distort distances by a factor at
most $\exp(C\int G)$ over the relevant time interval. Comparing
two transported points in the definition of $P_{j,a}$ gives
\[
 G(\tau)\le e^{C\int_0^\tau G}G(0)+
 C\int_0^\tau e^{C\int_v^\tau G}(G(v)^2+\nu K G(v))\dd v .
\]
The sum is continuous on smooth intervals by uniform rapid decay.
A first doubling argument with a bound twice the prescribed initial
upper bound gives \eqref{eq:short}. To justify continuation over
this interval, differentiating the transport equation $m$ times
gives an $H^m$ energy bound with coefficient $C_m(G+\nu K)$.
Indeed the undifferentiated transport cancels. For $1\le l\le m$
use the Gagliardo--Nirenberg inequality between $\nabla u_h$ in
$L^\infty$ and $\nabla^m u_h$ in $L^2$, with interpolation
parameter $(l-1)/(m-1)$, to estimate $\nabla^l u_h$.
Use the complementary parameter for $\nabla^{m-l+1}h$.
Hölder's inequality and the $H^m$ bound for the velocity operator
give the claim for $m\ge3$.

Now let $w=\theta(T-\tau)-h$, $z=\norm w_{\dot H^{-1/2}}^2$.
The trace argument implies continuity of $z$ at zero with value $Z_K^*$.
In testing the difference equation by $\Lambda^{-1}w$, the term
$u_w\cdot\nabla\theta$ disappears by integration by parts and
$u_w\cdot\nabla\Lambda^{-1}w=0$.
Transport by $u_h$ contributes at most $C\norm{\nabla u_h}_\infty z$.
To verify this last bound, freeze $u_h$ at the given time.
Composition with its volume-preserving flow for time $v$ has
$L^2$ norm one and $\dot H^1$ norm bounded by
$e^{|v|\norm{\nabla u_h}_\infty}$. Interpolation on the mean-zero
Hilbert scale and duality give a bound
$e^{|v|\norm{\nabla u_h}_\infty/2}$ in $\dot H^{-1/2}$.
Differentiate the squared-norm bounds at zero from both sides.

By interpolation the reverse dissipation on $w$ costs at most
$2\nu\norm w_2^{2\beta} z^{1-\beta}$.
For the residual $\nu\Lambda^\beta(1-S_L)h$ we need a bound in
$\dot H^{-1/2}$. If $\beta\le1/2$ it is at most
$C L^{\beta-1/2}\norm h_2$. For $\beta>1/2$ use
$C L^{\beta-3/2}\norm{\nabla h}_2\le C L^{\beta-1/2}$ by
\eqref{eq:short} and $K\le L$. Consequently
\[
 z'\le C K z+C z^{1-\beta}+C L^{\beta-1/2}\sqrt z .
\]
After multiplying by $e^{-CK\tau}$, integrate and bound the last two
terms by the corresponding powers of $\max_{0\le v\le\tau}z(v)$.
Young's inequality absorbs half of this maximum, leaving
\begin{equation}\label{eq:z}
 z\le C(Z_K^*+\tau^{1/\beta}+\tau^2 L^{2\beta-1})
 \le C'(Z_K^*+K^{-1/\beta})=:V_K .
\end{equation}

Let $\delta>0$ be the gap in \eqref{eq:jump}.
Choose $c\in(0,c_0]$ small enough that $\norm w_2\ge\delta/2$
on $0<\tau\le c/K$ for large $K$, by \eqref{eq:short}.
In addition, $h$ converges weakly to $b$ uniformly on these
shrinking intervals. In fact every fixed mode has bounded time
derivative there by \eqref{eq:ode} with reversed signs and
the bounded cutoff symbol, and $g_K\to b$ in $L^2$.
It follows by keeping a fixed finite set of modes and then enlarging
it that for any $R_K\to\infty$,
\[
 \limsup_{K\to\infty}\sup_{0\le\tau\le c/K}
 \norm{P_{>R_K}h}_2^2\le (e^{2^{\beta+1}\nu c}-1)\norm b_2^2 .
\]
Here $P_{>R}$ is sharp projection to $|k|>R$.
Decrease $c$ so the right side is less than $\delta^2/256$.
Take $R_K=\delta^2/(64V_K)$. By \eqref{eq:z} the low part of
$w$ has norm at most $\delta/8$. Thus the high part of $\theta$
has norm at least $\delta/4$ for large $K$, giving
$\norm{\theta(T-\tau)}_{\dot H^{\beta/2}}^2\gtrsim V_K^{-\beta}$.
If consecutive $K$ have ratio $\lambda>1$, integrate on the disjoint
intervals $c/(\lambda K)<\tau\le c/K$ and use \eqref{eq:balances}.
This proves \eqref{eq:flex}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:jump}]
For \eqref{eq:jump-test} take $K=N^d$ and $g_K=S_N b$.
The sum of the block bounds $C2^{(1-\alpha)j}$ up to $2^j\le4N$
is $O(K)$, and $Z_K^*\le X_N$. Apply Lemma~\ref{lem:flex}.
If $b\in B^{(1-\beta)/(2\beta)}_{2,\infty}$, use $\alpha=0$.
Geometric summation gives $X_N=O(N^{-1/\beta})$.

For \eqref{eq:jump-avg} put $b_j=\Delta_j b$ and $a_0=3/4$.
Let
\[
 F_i(x)=2^i P_{i,a_0} b_i(x),\qquad B_j(x)=\sum_{i\le j}F_i(x).
\]
Take real even smooth annular multipliers $Q_j$ equal to one
on the support of the corresponding blocks, with uniformly bounded
overlap. For $K=2^k$ use the trigonometric polynomial
\[
 g_K=\sum_{0\le j\le k/\beta} Q_j
         \big(b_j\mathbf1_{\{B_j\le K\}}\big).
\]
For each fixed $j$ the indicator eventually equals one everywhere.
Bounded overlap and $\sum\norm{b_j}_2^2<\infty$ give $g_K\to b$
in $L^2$ and
\begin{equation}\label{eq:clip}
 Z_K^*\lesssim K^{-1/\beta}\norm b_2^2+
   \sum_{j\le k/\beta}2^{-j}\int |b_j|^2\mathbf1_{\{B_j>K\}}.
\end{equation}

If $B_j(y)\le K$ then
$B_j(x)\le(1+2^j\operatorname{dist}(x,y))^{a_0}K$.
It follows that
\[
 2^jP_{j,a}(b_j\mathbf1_{\{B_j\le K\}})(x)
 \le C F_j(x)(1+B_j(x)/K)^{-4/3}.
\]
Indeed the excess exponent in the distance weight is
$(a-a_0)/a_0=4/3$. Sum the right hand side by comparison with
$\int_0^\infty(1+t/K)^{-4/3}\dd t$ on intervals between consecutive
partial sums. The multipliers $\Delta_i Q_j$ vanish unless
$|i-j|\le C$ and have uniformly bounded weighted kernel norms.
Hence $\mathcal G(g_K)\lesssim K$ as required.

We have $\norm{F_i}_p\lesssim2^i\norm{b_i}_p$.
To check this, use $b_i=Q_i b_i$ and Jensen's inequality for the
absolute kernel, bounding $|b_i(y)|^p$ by the convolution of
$|b_i|^p$ with $C_M2^{2i}(1+2^i\operatorname{dist}(y,0))^{-M}$.
Divide by $(1+2^i\operatorname{dist}(x,y))^{a_0p}$ and take the
supremum in $y$. The resulting kernel is bounded by the same
expression centered at $x$ with exponent $a_0p>2$, and so has
bounded integral.

Let $v_j=2^{\sigma j}\norm{b_j}_p$. Multiply \eqref{eq:clip}
by $2^{k/\beta}$ and sum for $n\le k<2n$.
The sum of $2^{k/\beta}$ over $2^k<B_j$ is at most $C B_j^{1/\beta}$.
Consequently
\begin{align*}
 \sum_{n\le k<2n}2^{k/\beta}Z_{2^k}^*
 &\lesssim n+\sum_{j\le2n/\beta}2^{-j}\int |b_j|^2 B_j^{1/\beta}\\
 &\lesssim n+\sum_{j\le2n/\beta}v_j^2
       \left(\sum_{i\le j}2^{-(1-\sigma)(j-i)}v_i\right)^{p-2}\\
 &\lesssim n+\sum_{j\le2n/\beta}v_j^p .
\end{align*}
We used Hölder's inequality, $p-2=1/\beta$ and
$1+2\sigma=(1-\sigma)/\beta$, then the sequence Hölder and Young
inequalities. If a jump occurs, convexity of
$x\mapsto(1+x)^{-\beta}$ and \eqref{eq:flex} imply
\[
 \sum_{n\ {\rm dyadic}}n
    \left(1+\frac1n\sum_{j\le2n/\beta}v_j^p\right)^{-\beta}<\infty .
\]
For every large $m$ choose the largest dyadic $n\le\beta m/2$.
Along the sequence in \eqref{eq:jump-avg} the corresponding terms
are bounded below away from zero, a contradiction.

Finally, the weak $L^p$ hypothesis bounds the distribution function
of $|b_j|$ by $\min(1,C2^{-\sigma pj}t^{-p})$. Integrating up to
the uniform bound $C\norm b_\infty$ gives $v_j^p\le C(1+j)$.
Since $1+1/\beta>2$, this suffices in \eqref{eq:jump-avg}.
\end{proof}

%% file: global.tex
\section{Global solutions with a large lowest eigenspace}\label{sec:global}

We return to the square torus. For dyadic $N\ge1$ define
\[
 \Y_N(a)=\sum(\min(r,N)^5-1)^2|a_k|^2,\qquad
 \D_N(a)=\sum r^\beta(\min(r,N)^5-1)^2|a_k|^2.
\]
The notation excludes the zero mode throughout. At $r=1$ these
weights vanish. Let $M_0=\M(a(0))$ and $E_0^*=\mathcal E(a(0))$.

\begin{thm}[Initial spectral criterion]\label{thm:global}
Assume that $B>0$, $L\ge1$ satisfy
\begin{align}
 65536\,\frac{120B}{2^\beta-1}&\le\nu,\qquad
 65536\cdot10\sqrt{M_0}\le\nu L^\beta,\label{eq:small}\\
 8L^4 E_0^*&\le B^2 L^{2\beta},\label{eq:excess}\\
 \Y_N(a(0))&<B^2N^{6+2\beta}\qquad\text{for every dyadic }N\ge1.
 \label{eq:envelope}
\end{align}
Then the unique smooth solution exists for all time. The non-strict
version of \eqref{eq:envelope} holds at every time and the $H^5$ norm
is uniformly bounded by a constant allowed to depend on the datum.
\end{thm}

\begin{proof}
First suppose the non-strict envelope holds at a fixed time.
For a dyadic $R\ge2$ and $\max(1,R/2)<r\le R$, we have $r\ge\sqrt2$,
so
\[
 \frac{r}{r^5-1}\le \tfrac54 r^{-4}\le20R^{-4}.
\]
There are at most $9R^2$ modes in the shell. Cauchy--Schwarz bounds
their contribution to $g_N$ by $60 B R^\beta$ when $R\le N$.
The four unit modes contribute at most $2\sqrt{M_0}$. Hence
\begin{equation}\label{eq:g5}
 g_N\le2\sqrt{M_0}+\frac{120 B}{2^\beta-1}N^\beta
 \quad\text{for dyadic }N\ge1 .
\end{equation}

On every closed regular time interval the rapid decay is uniform,
so $\Y_N$ is bounded there independently of $N$. Only finitely many
thresholds can be reached on that interval. At a first contact with
any threshold, all non-strict bounds hold and \eqref{eq:g5} applies.
Since $1-1/r\ge1/4$ for $r>1$, the excess balance gives
\[
 \Y_N(t)\le4N^{10} E_0^*\le\tfrac12 B^2N^{6+2\beta}
 \qquad (N\le L)
\]
by \eqref{eq:excess} and $4-2\beta>0$. Thus the touching cutoff
$N$ exceeds $L$, in particular $N\ge2$.
At contact, $\Y_{N/2}\le2^{-6-2\beta}\Y_N$ and
\[
 \D_N\ge(N/2)^\beta(\Y_N-\Y_{N/2})
       \ge \tfrac{63}{128}N^\beta\Y_N .
\]
Using \eqref{eq:flux5}, \eqref{eq:g5} and \eqref{eq:small} yields
\[
 \Y_N'\le4096\,g_N\Y_N-2\nu\D_N
 \le \left(\frac18-\frac{63}{64}\right)\nu N^\beta\Y_N<0 .
\]
This contradicts first contact from below. The argument applies
before any proposed violation, hence on the entire smooth interval.

Finally for $r\ge L$ we can round up in \eqref{eq:g5} and obtain
$g_r\le 4\nu r^\beta/65536$. The high-frequency term on the right of
\eqref{eq:high} at $m=5$ is thus absorbed by $\nu D_5$.
The remaining low sum is uniformly bounded by a constant depending
on $L$ and $M_0$. Hence $E_5'+\nu E_5\le C$ since $D_5\ge E_5$.
This proves both the asserted uniform bound and continuation.
\end{proof}

\begin{rem}\label{rem:equiv}
Up to absolute factors the cap condition controls the critical
$B^s_{2,\infty}$ norm off the unit shell. Indeed a bound on
$\Y_N/N^{6+2\beta}$ bounds
$R^{2s}\sum_{R/2<r\le R,\,r>1}|a_k|^2$ by taking $N=R$.
Conversely, given a bound $P^2$ on these shell quantities,
sum $P^2 R^{10-2s}$ over $R\le N$ and
$P^2 N^{10}R^{-2s}$ over $R>N$. Both geometric sums are bounded
by a constant times $P^2 N^{6+2\beta}$. The additional low-frequency
condition \eqref{eq:excess} is essential to the proof given above.
\end{rem}

\begin{proof}[Proof of Theorem~\ref{thm:large}]
Fix $B>0$ sufficiently small for the first part of \eqref{eq:small}
and choose $m>M$. For dyadic $n\ge2$ and a finite set $\mathcal P$
of dyadic integers $p\ge n$ containing $n$, take
\begin{equation}\label{eq:example}
 \theta_0(x,y)=2m\cos x+\frac B4\sum_{p\in\mathcal P} p^{-s}\cos(py).
\end{equation}
The two coefficients at $(0,\pm p)$ are both $B p^{-s}/8$.
Thus $2m^2<M_0\le 2m^2+B^2$ and
$E_0^*\le(B^2/32)n^{-2s}/(1-2^{-2s})$.
Choose $L$ large enough for \eqref{eq:small} with the displayed
upper bound for $M_0$, then $n$ large enough for \eqref{eq:excess}.
Neither choice depends on $R,H$. The envelope follows from
\[
 \Y_N\le\frac{B^2}{32}
 \left(\frac{N^{10-2s}}{1-2^{-(10-2s)}}+
       \frac{N^{10-2s}}{2^{2s}-1}\right)
 < B^2 N^{6+2\beta}.
\]
Each selected $p>R$ contributes exactly $B^2/32$ to the prescribed
tail. Include enough of them to exceed $H^2$.
At the absent mode $(1,n)$ the two ordered inputs give
\[
 \dot a_{(1,n)}(0)=(n-1)m B n^{-s}/8>0 .
\]
The right derivative implies nonvanishing for all sufficiently
small positive times. The other asserted inequalities follow directly
from \eqref{eq:example}. Apply Theorem~\ref{thm:global}.
\end{proof}

%% file: oscillatory.tex
\section{A Fourier estimate for a short vertical period}\label{sec:short}

Here we give an explicit criterion that already gives growing
amplitudes for a fixed two-dimensional shape. The next section
allows a large vertical average. The first argument keeps all
multipliers diagonal in the physical Fourier variables.

Let $L\ge2$ be an integer and restrict the Fourier support to
$\mathcal G_L=\Z\times L\Z$. Set
\[
 d_k=1+|k_1|+|k_2|/L,\qquad
 V_k(u)=
 \begin{cases}
  (L+d_k)^2 d_k^4 & k_2=0,\\
  (d_k+u)d_k^5 & k_2\ne0 .
 \end{cases}
\]
A mode with $k_2=0$ will be called a mean mode.

\begin{prop}[An explicit bound]\label{prop:short}
Let $P=\nu L^\beta$. If a smooth real mean-zero datum has support in
$\mathcal G_L$ in frequency space and
\begin{equation}\label{eq:short-input}
                 \sum_k e^{d_k}V_k(1)|a_k(0)|<2^{-48}P ,
\end{equation}
then its solution is smooth for all time.
\end{prop}

\begin{lem}\label{lem:short-symbol}
If $p,q\in\mathcal G_L$, $u\ge1$, $D=d_p+d_q$ and
$b(p,q)=(Jp\cdot q)/|p|$ with $b(0,q)=0$, then
\begin{equation}\label{eq:short-symbol}
 V_{p+q}(u)|b(p,q)+b(q,p)|
 \le 2^{20}(u^{-1}+L^{-1})D V_p(u)V_q(u).
\end{equation}
\end{lem}
\begin{proof}
Write $d=d_p$, $e=d_q$. If $p$ is a non-mean mode then
$|b(p,q)|\le2de$ by $|p|\ge L$.
First take two non-mean inputs with $d\ge e$.
For a non-mean output, $V_{p+q}\le 64d^5(d+u)$.
Use $V_q\ge ue^5$ to obtain the bound. For a mean output use
$V_{p+q}\le2D^6+2L^2D^4$. The first term is treated as above.
For the second, $p_2=-q_2\ne0$, and hence
\[
 |b(p,q)+b(q,p)|
 =\frac{|p_2|\,|p_1+q_1|\,|p_1^2-q_1^2|}
          {|p|\,|q|(|p|+|q|)}
 \le D^3/L^2 .
\]
The resulting $2D^7$ is at most $256d^7$, and
$V_pV_q\ge d^6u e^5$.

For $p$ mean and $q$ non-mean the symbol sum is bounded by $Le+d$.
If $d\le e$ use $V_{p+q}\le64V_q$ and $V_p\ge L^2$.
If $d\ge e$, divide $64d^5(d+u)(Le+d)$ by $V_pV_q$.
For the term with $d$ in $d+u$ use
$V_p\ge Ld^5,\ V_p\ge d^6,\ V_q\ge ue^5$.
For the term with $u$ use $V_p\ge L^2d^4,\ V_p\ge Ld^5$
and the same bound for $V_q$. These contributions are at most
$128d/u$ and $128d/L$, respectively. The symbol of two mean inputs
vanishes.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:short}]
Use Fourier boxes as in Section~\ref{sec:eq}. The lattice is
invariant because it is closed under addition and the finite system
has unique solutions. On $[0,t_*]$ define
\[
 \begin{split}
 t_*&=24P^{-1}\log L,\qquad u=e^{Pt/4},\\
 \rho&=1+(u^{-1}-1)/16-Pt/(64L),\\
 W_k&=e^{\rho d_k}V_k(u),\qquad
 D_k=P(u^{-1}+L^{-1})d_k/256 .
 \end{split}
\]
Then $\rho\ge1/2$ and $\rho' d_k=-4D_k$. On non-mean modes
the logarithmic derivative of $V_k$ is at most $P/4\le\nu |k|^\beta/4$.
Consequently $W_k'\le(\nu |k|^\beta-2D_k)W_k$ for all modes of
the sublattice. Put $E=\sum W_k|a_k|$, $G=\sum D_kW_k|a_k|$.
By Lemma~\ref{lem:short-symbol} and $d_{p+q}\le d_p+d_q$,
\[
 2^{-48}P\,W_{p+q}|b(p,q)+b(q,p)|
             \le (D_p+D_q)W_pW_q .
\]
Pairing the two input orders, with the factor $1/2$, bounds the
advective contribution by $GE/(2^{-48}P)$. At a first contact
$E=2^{-48}P$ the derivative would thus be at most $-G<0$.
To justify this at a vanishing coefficient, take the linear minorant
of each norm given by its direction at contact, choosing zero at a
zero coefficient. The weighted sum of these minorants touches the
same level from below and its derivative satisfies the displayed
bounds. This proves $E\le2^{-48}P$ throughout the interval.

We have $(1+|k|)^3\le L^3 V_k(u)$ since $d_k\ge1$. Thus the
order-three norm is uniformly bounded on $[0,t_*]$. At $t_*$,
$u=L^6$ and
\[
 L(1+|k|)^5\le V_k(L^6)
\]
on both parts of the lattice. Indeed $1+|k|\le Ld_k$ on all modes,
and $1+|k|=d_k$ on mean modes. By the compactness argument of
Section~\ref{sec:eq} and passage to the limit in finite sums,
the actual solution exists through $t_*$ with
$E_5^{1/2}(t_*)\le 2^{-48}P/L\le2^{-48}\nu$.
For completeness, $g_\infty\le4 E_5^{1/2}$ by summing $|k|^{-8}$
over the $8n$ points of maximum coordinate norm $n$.
Estimate~\eqref{eq:high} with $C_5=4096$ keeps $E_5^{1/2}$ below
$2^{-30}\nu$ thereafter and gives continuation.
\end{proof}

\begin{cor}\label{cor:two-fast}
Let $L\ge2$ be an integer and $d(j,m)=1+|j|+|m|$. Suppose a smooth real profile $F$ has
$\wh F(j,0)=0$ for all $j$ and
\begin{equation}\label{eq:shape}
 \sum_{j,m} (d(j,m)+1)d(j,m)^5 e^{d(j,m)}|\wh F(j,m)|\le M,
 \qquad M\ge1.
\end{equation}
Then $A F(x,Ly)$ gives a global smooth solution whenever
$|A|\le \nu L^\beta/(2^{50}M)$. In particular, with
\[
          \theta_0=2A\cos(Ly)+2A\cos(x+2Ly)
\]
the range $0<|A|\le c\nu L^\beta$ works with an absolute $c>0$.
In this range the mode $(1,3L)$ is initially absent and
$|a_{(1,3L)}(t)|>A^2t/2$ for all sufficiently small $t>0$.
\end{cor}

\begin{proof}
Under the integer covering each label $(j,m)$ contributes
$A\wh F(j,m)$ at $(j,Lm)$ and nowhere else. The map is injective,
so \eqref{eq:shape} implies \eqref{eq:short-input}. For the
two cosines use the same finite $M$ for every $L$. The two
positive input modes in the two possible orders give
\[
 \dot a_{(1,3L)}(0)=-A^2\left(1-\frac{L}{\sqrt{1+4L^2}}\right).
\]
These are the only contributions, and the derivative has magnitude
strictly greater than $A^2/2$.
\end{proof}

%% file: moving.tex
\section{A large vertical average and rapidly varying data}\label{sec:moving}

We prove Theorem~\ref{thm:moving}. Multiplication of the second
coordinate by $K$ creates a large gap between the vertical mean
and every nonzero vertical frequency. It also puts a factor $K$
in front of transport by the mean velocity. We retain the gap
by working on an exact sublattice. To handle the large transport
we translate the fast coordinate by the displacement induced by
the evolving mean. The fractional Laplacian in these coordinates
will be kept in its exact conjugated form.

\subsection{An analytic estimate with a small radius}
For $0<r_0\le1/4$ write
\[
 \mathcal F_{r_0}(F)=
 \sum_{j,m\in\Z}(1+|j|+|m|)^{16} e^{2r_0(|j|+|m|)}
                              |\wh F(j,m)|.
\]
In this section $\mathcal R=J\nabla\Lambda^{-1}$. Constants in
$\lesssim$ may depend on $\beta$ and the fixed profile bound.

\begin{prop}\label{prop:small-radius}
Let $K\ge1$ be an integer. For all real mean-zero $F$ with
$\mathcal F_{r_0}(F)\le M_*$, the solution $h$ from $A F(x,Ky)$
is global provided
\begin{equation}\label{eq:small-radius}
       |A|/(\nu K^\beta)\le c_*r_0 ,
\end{equation}
where $c_*>0$ depends only on $\beta,M_*$. With $v=\mathcal R h$,
\begin{align}
 \int_0^\infty(\norm{\nabla h}_\infty+\norm{\nabla v}_\infty)\dd t
       &\le C_* |A| K^{1-\beta}/\nu,\label{eq:large-strain}\\
 \sup_{t\ge0}\norm{h(t)}_{H^7}&\le C_* |A|(K+r_0^{-1})^{C_*}
                    \label{eq:large-sob}
\end{align}
for $C_*$ with the same dependence.
\end{prop}

\subsection{Equations in the translated coordinate}
Take $A>0$ by changing $F$ if necessary. The case $A=0$ is immediate.
Set
\[
 z=\nu K^\beta t,\qquad \eps=A/(\nu K^\beta),\qquad
 \frac{h(t,x,y)}{A}= B(z,x)+g(z,x,Z),\qquad Z=K(y-\Gamma(z,x)).
\]
The vertical average is $B$ and $g$ has mean zero in $Z$.
Take $\Gamma(0,x)=0$ and
$\Gamma_z=\eps\partial_x|\partial_x|^{-1} B$.
Use $C=\Gamma_x$, and let $\Pi$ be the $Z$ average.
For $m\ne0$ dual to $Z$, put
\begin{align*}
 V_m f&=e^{-imK\Gamma} f,\\
 T_m&=V_m^{-1}(m^2-K^{-2}\partial_x^2)^{-1/2}V_m,\qquad
 S_m=V_m^{-1}(m^2-K^{-2}\partial_x^2)^{\beta/2}V_m .
\end{align*}
Write $T,S$ for the corresponding operators on fields of zero
vertical average. Unitarity on $L^2_x$ gives
$\norm{T_m}\le1/|m|$ and $S_m\ge |m|^\beta$.

The fast stream function divided by $A$ is $K^{-1}Tg$.
The two physical derivatives act by $\partial_x-KC\partial_Z$
and $K\partial_Z$. Thus the fast velocity divided by $A$ is
\[
             (-(Tg)_Z,\ K^{-1}(Tg)_x-C(Tg)_Z).
\]
Its action on $Z$ is $(Tg)_x$. Transport by the mean cancels the
time derivative of the translation. Consequently the equations are
\begin{equation}\label{eq:translated}
 \begin{aligned}
 C_z&=-\eps|\partial_x| B,\\
 B_z+K^{-\beta}|\partial_x|^\beta B&=\eps\Pi\mathcal N,\\
 g_z+Sg&=\eps\big((Tg)_Z B_x+(1-\Pi)\mathcal N\big),\\
 \mathcal N&=(Tg)_Zg_x-(Tg)_xg_Z .
 \end{aligned}
\end{equation}
Here and throughout the proof $\Pi\mathcal N$ has zero spatial
mean by the divergence identity for the Jacobian. The initial
mean and fast field are $\Pi F$ and $(1-\Pi)F$.

\subsection{Counting derivatives in both variables}

Fix $p=k=6$. For $0<r\le d\le1$ define
\begin{align}
 U_n(d,r)&=d^{\min(n,p)}r^{(n-p)_+},\qquad
 w_{ij}=\frac{(1+i+j)^k U_{i+j}(d,r)}{i!\,j!},\nonumber\\
 \norm{f}_{d,r}&=\sum_{m\in\Z}\sum_{i,j\ge0}
 w_{ij}|m|^j\norm{\partial_x^i f_m}_{L^2_x} .                   \label{eq:two-radii}
\end{align}
Set $|m|^0=1$ also at $m=0$. We use
\[
 G=\norm{g}_{d,r},\quad B_0=\norm{B}_{1,r},\quad
 C_0=\norm{C}_{1,r},\quad G_\beta=\norm{|\partial_Z|^\beta g}_{d,r}.
\]
The symbols $G_1,B_1,C_1$ stand for the derivatives of
$G,B_0,C_0$ with respect to $r$ with functions and $d$ held fixed.
This convention for $G_1$ refers to the derivative of the norm
weights. Only exponents $0<\beta<1$ occur in $G_\beta$.

For $0\le j\le i$ and $l=0,1,2$ one has
\begin{equation}\label{eq:shifted-weight}
                      U_{i+j}\le d^{-l}U_i U_{j+l}.
\end{equation}
Indeed $U_n=d^n(r/d)^{(n-p)_+}$, and
$(i+j-p)_+\ge(i-p)_++(j+l-p)_+$. If $i\ge p$, use
$(j+l-p)_+\le j$. If $i<p$ the only case requiring a check
is $j+l>p$, when $i\ge j\ge p-1\ge l$.

Write $\norm{f}=\norm{f}_{d,r}$ within the next estimates and let
each $\partial$ denote either label derivative. We have
\begin{align}
 \norm{f h}&\lesssim d^{-1}\norm{f}\norm{h},\nonumber\\
 \norm{\partial f\,\partial h}
 &\lesssim d^{-2}\big(\norm{\partial f}\norm{h}
                         +\norm{f}\norm{\partial h}\big),\label{eq:prod-label}\\
 \norm{\partial f}&\lesssim d^{-1}\norm{f}+\partial_r\norm{f}.
 \nonumber
\end{align}
The factorials cancel the two Leibniz coefficients, using
$|m_1+m_2|^j\le(|m_1|+|m_2|)^j$ for the second one. For the first
two inequalities, let $i\ge j$ now denote the two \emph{total}
orders in the product expansion, without the displayed derivatives.
Give the larger slot the $L^2_x$ bound and the polynomial weight,
at cost $2^k$. For the smaller slot take a spatial supremum using
$\norm{u}_\infty\lesssim\norm{u}_2+\norm{\partial_x u}_2$.
Shift the indices for that extra derivative and for the displayed
derivative on this slot when present. The factorial ratio costs
at most $(j+2)^2$, paid for by the unused polynomial weight.
Apply \eqref{eq:shifted-weight} to the shifted indices and sum.
The last estimate follows by shifting a single index and using
$n\le(p+1)(n-p)$ when $n>p$.

For a factor from the mean we can improve the product estimate to
\begin{equation}\label{eq:mixed-label}
        \norm{f B_x}\lesssim (B_0+d^{p-1}B_1)\norm{f}.
\end{equation}
For the entries of the derivative array of $B_x$ with indices
$0\le i\le p-2$ use their sup norms, bounded by a constant times
$B_0$. The part at $i=p-1$ costs at most $c d^{p-1} B_0$ in
\eqref{eq:two-radii}. The remaining part costs at most $c d^p B_1$
by the single index shift. On these last two parts use the first
product bound, paying one factor $d^{-1}$. When using such a
restricted sum, its supremum estimate on a derivative uses only
the derivative itself and its successor. Both are in the tail.

\subsection{Commutators with the phase}
Put
\[
 \delta_C=\sum_{i=1}^{p-2}\frac{(1+i)^k d^i}{i!}
             \norm{\partial_x^i C}_\infty+d^{p-2}C_0 .
\]
For $\delta_C$ sufficiently small in terms of $\beta$ we claim
\begin{align}
 \sum_{m\ne0}\sum_{i,j\ge0}w_{ij}|m|^j
       \norm{[\partial_x^i,S_m]g_m}_2&\le G_\beta/4,\nonumber\\
 \norm{Tg}+\norm{(Tg)_Z}&\lesssim G,\label{eq:phase-bound}\\
 \norm{(Tg)_x}&\lesssim G_1+d^{-1}(1+C_0+C_1)G .\nonumber
\end{align}
The proof uses reality of the full phase. For $m\ne0$ and
$y'\in\R$ put $h'=y'/(K|m|)$. Before conjugation the kernel for
$T_m$ integrates translations $x\mapsto x-h'$ on the periodic lift
against $|m|^{-1}P(y')\dd y'$. The ungauged operator for $S_m$ is
$|m|^\beta$ times the identity plus $|m|^\beta$ times the integral
of the function minus its translate against $Q(y')\dd y'$, with
\begin{align*}
 P(y')&=\frac{1}{\sqrt\pi}\int_0^\infty e^{-v}v^{-1/2}
                  \frac{e^{-(y')^2/(4v)}}{\sqrt{4\pi v}}\dd v,\\
 Q(y')&=\frac{\beta}{2\Gamma(1-\beta/2)}
               \int_0^\infty e^{-v}v^{-1-\beta/2}
                  \frac{e^{-(y')^2/(4v)}}{\sqrt{4\pi v}}\dd v .
\end{align*}
These follow from the gamma integral and the heat representation
of a positive fractional power. For $l\ge1$,
\begin{equation}\label{eq:phase-moment}
        \int_\R |y'|^l(P+Q)(y')\dd y'\le c_\beta^{l+1}l!.
\end{equation}
Indeed $\exp(|y'|/2)-1$ is integrable against both densities.
In the heat integral its Gaussian average is $O(\sqrt v)$ for
$v\le1$ and $O(e^{v/4})$ otherwise. Here $\beta<1$ is used.

Conjugation multiplies the translation by
$e^{imK(\Gamma(x)-\Gamma(x-h'))}$. First separate the term with
all derivatives on $g_m$, giving $T_m\partial_x^i g_m$ or
$S_m\partial_x^i g_m$. For every other term use the Taylor
expansion in the differentiation variable, factoring out the
undifferentiated exponential of modulus one. At order $l$ in the
increment of the exponent, the factorial rule contributes $1/l!$
and $l$ derivatives of positive orders $i_1,\ldots,i_l$. Each
derivative of the exponent is bounded by
\[
                    |y'|\int_0^1
               |\partial_x^{i_j} C(x-\zeta h')|\dd\zeta .
\]
These are estimates on real translates, uniform in $m$.
Entries with $1\le i_j\le p-2$ take their indicated supremum bounds.
The remaining derivative array of $C$ has norm at most
$d^{p-1} C_0$ before taking a supremum. Give the largest total
order among these remaining factors and $g_m$ the $L^2$ norm
and polynomial weight. Use \eqref{eq:shifted-weight} repeatedly,
starting with this largest order and adding each other factor.
There is at most one factor $d^{-1}$ per high-order $C$ array.
Indeed, if $g_m$ needs a supremum, one such array has the $L^2$
slot. The additional polynomial factor in $l+1$ is bounded by
a fixed exponential in $l$. Thus \eqref{eq:phase-moment} gives
a bound by $\sum_{l\ge1}(c_\beta'\delta_C)^l$ times the input
norm with multiplier $|m|^\beta$ or $|m|^{-1}$, respectively.
This proves the first two estimates of \eqref{eq:phase-bound}.

For the last one write $(Tg)_x=Tg_x+[\partial_x,T]g$.
The commutator gives one extra factor
$imK(C(x)-C(x-h'))$. Dividing its absolute value by $|y'|$
leaves an average bound involving $C_x$.
Treat this as one full additional input of norm at most
$c(C_0+C_1)$ by shifting its index at $d=1$.
It costs at most one more factor $c/d$ and an extra moment in
\eqref{eq:phase-moment}. The resulting factor $l+1$ in the
series preserves convergence. This proves the claim.

\subsection{The two radii and global existence}
Project \eqref{eq:translated} onto finite symmetric rectangles in
the two label frequencies, applying the exact operators before
projection. The equation for $C$ needs no additional projection.
These finite smooth systems preserve reality and both mean
conditions. Each projection is contractive on the $L^2_x$
derivative norms used here. In the leading term of $S_m$ the
test derivative is already in the projection range, so the
lower bound $|m|^\beta$ is unchanged. All norm inequalities below
hold almost everywhere in time. At a zero of a differentiated
coefficient one can use the upper derivative bound by the norm
of the inhomogeneity. For any fixed truncation the differentiated
sums are locally absolutely convergent.

Choose $M_1\ge1$, depending only on $M_*$, to bound $G(0)+B_0(0)$.
This is possible uniformly in $r_0$. For each input Fourier
coefficient the sum over total order in \eqref{eq:two-radii}
has weight at most
\[
 \sum_{n\ge0}(1+n)^k U_n(d,r)\frac{a^n}{n!}
             \le c(1+a)^{p+k} e^{ra},\qquad a=|j|+|m|,
\]
by shifting the factorial by $p$ for $n>p$.

Set $d=d_0(1+z)^{-2}$, $r=r_0(1+z)^{-3}$,
$R=-r'=3r_0(1+z)^{-4}$ and
\[
          H=B_0+d^2 C_0,\qquad H_1=B_1+d^2 C_1,\qquad E=H+G .
\]
Take $0<d_0\le1/4$ small below. We can assume $r_0\le d_0$
by reducing $r_0$ by at most a fixed factor and adjusting $c_*$
in \eqref{eq:small-radius}. Suppose on an initial interval that
\begin{equation}\label{eq:bootstrap-phase}
                 E\le4M_1,\qquad G\le3M_1 e^{-z/2}.
\end{equation}
The mean equation for $C$ gives
$\norm{\partial_x^i C}_\infty\lesssim M_1\eps z$ for $i\le p-2$
from the first $p$ derivatives of $B$. Hence
$\delta_C\lesssim M_1(d\eps z+d^{p-4})$,
which is sufficiently small for \eqref{eq:phase-bound} by choosing
$d_0$ small in terms of $M_1,\beta$, assuming $\eps\le1$.

The two norm inequalities now read
\begin{equation}\label{eq:mean-fast}
 \begin{aligned}
 H'+R H_1+K^{-\beta} B_0
 &\le c_p\eps d^2(B_0+B_1)+\mathcal E,\\
 G'+R G_1+\tfrac34 G_\beta
 &\le c\eps(B_0+d^{p-1}B_1)G+\mathcal E,\\
 \mathcal E&=\eps P_*(z)G\big(G_1+(1+H_1)G\big)
 \end{aligned}
\end{equation}
with $P_*(z)=c_1(1+z)^b$ independent of $r_0,\eps,K$.
In detail, $B$ has spectral gap one in $x$, and the weight $d^2$
on the equation for $C$ produces the first error in the first
line. The leading $S$ term and \eqref{eq:phase-bound} give the
coefficient $3/4$. The linear term with $B_x$ uses
\eqref{eq:mixed-label}. For the Jacobian use
\eqref{eq:prod-label} and \eqref{eq:phase-bound}, obtaining
\[
 \norm{\mathcal N}_{d,r}
 \lesssim d^{-2}G\big(G_1+d^{-1}(1+C_0+C_1)G\big).
\]
We have $\norm{\Pi\mathcal N}_{1,r}\le d^{-p}\norm{\mathcal N}_{d,r}$
directly from the weights. Since $d^2 C_0\le4M_1$ and
$d^2 C_1\le H_1$, only fixed powers of $d^{-1}$ enter $P_*$.
The derivatives of the weights in $d$ have favorable sign.

Take $\xi=1/(2000M_1)$. For $\eps\le c_*r_0$ with $c_*$ small,
\begin{align*}
 c_p\eps d^2&\le R/16,\qquad
        c_p\int_0^\infty\eps d^2\dd z\le 1/32,\\
 c\eps d^{p-1}+\eps P_*(z)G&\le\xi R,\qquad
        4c\eps M_1+2\eps P_*(z)G\le 1/16.
\end{align*}
Indeed $d^2=d_0^2(1+z)^{-4}$ and the polynomial in the last two
bounds is multiplied by $e^{-z/2}$. Adding the inequalities in
\eqref{eq:mean-fast} and using $G\le G_\beta$ gives
\[
 E'+\tfrac12 R(G_1+H_1)+\tfrac58 G_\beta+K^{-\beta} B_0
       \le c_p\eps d^2 E .
\]
In particular $E\le2M_1$, $\int R H_1\dd z\le4M_1$ and
$\int B_0\dd z\le2M_1 K^\beta$ on this interval. The second
inequality separately gives
$G'+5G/8\le2\xi R H_1G$, hence $G\le 2M_1 e^{-5z/8}$.
Both bounds in \eqref{eq:bootstrap-phase} improve strictly, so
the estimates hold for all $z$.

On every bounded interval both radii stay positive, giving
bounds for every fixed spatial derivative. For fixed $K$ the
smooth translation, the ordinary Fourier multipliers and the
inverse translation have uniform bounds between any fixed
derivative orders allowing a sufficiently large finite loss.
Equivalently, one can apply the physical multipliers to the
smooth periodic lift and then undo the change of variables.
Equation~\eqref{eq:translated} therefore bounds the first time
derivatives in every fixed spatial order. By diagonal compactness
there is a limit, smooth in space, solving the integral equations.
Differentiating those equations recovers smoothness in time.
Reconstruction gives a global solution of \eqref{eq:sqg}, unique
by Section~\ref{sec:eq}.

\subsection{Physical estimates}
The first three label derivatives of $g$ and $Tg$ in
$\ell^1_m L^2_x$ cost at most $c d^{-3}G$. This controls the
first two derivatives in sup norm. The first two derivatives of
$C$ and $C$ itself cost at most $c M_1 d^{-2}$ in sup norm.
The derivative of the mean velocity is bounded by $cB_0$.
Using the formula for the physical velocity,
\[
 \norm{\nabla h}_\infty+\norm{\nabla v}_\infty
    \lesssim |A|\big(B_0+K(1+z)^{b'}e^{-5z/8}\big).
\]
Integration in $\dd t=\dd z/(\nu K^\beta)$ gives
\eqref{eq:large-strain} since $K^\beta\le K$.
Higher derivatives of the fast field cost a fixed polynomial in
$K,r^{-1},d^{-1},C_0$ times $G$. The exponential decay absorbs
all powers of $z$ in this estimate. For the seventh derivative
of the mean use the linear Duhamel formula in $H^7$.
Direct differentiation of the Jacobian gives
$\norm{\Pi\mathcal N}_{H^7_x}\lesssim r_0^{-b''}
(1+z)^{b''}e^{-5z/4}$ with a fixed $b''$. This is integrable.
Contractivity of the mean evolution gives \eqref{eq:large-sob}
and completes the proof of Proposition~\ref{prop:small-radius}.

\subsection{Perturbations on the full torus}
The following elementary stability estimate tracks the dependence
on the integrated gradients. Normalize $\nu=1$ by
Section~\ref{sec:scaling}. Let $h$ be any global smooth mean-zero
solution with velocity $v$, and write
\[
 J(t)=\norm{\nabla h(t)}_\infty+\norm{\nabla v(t)}_\infty,\quad
 I=\int_0^\infty J(t)\dd t,\qquad
 L=1+\sup_{t\ge0}\norm{h(t)}_{H^7}.
\]
Suppose $I,L$ are finite. Every smooth real mean-zero perturbation
of $h(0)$ of $H^6$ norm at most $c L^{-2}e^{-C I}$ gives a
global solution, for absolute $c,C>0$.

Indeed, let $w$ be the difference and $u_w=\mathcal R w$.
On its interval of smooth existence
$\norm{w(t)}_2\le e^{-t+I}\norm{w(0)}_2$ by the energy estimate
and the unit spectral gap. Write $X=\norm{w}_{H^6}$ using the
sum of squared derivative norms. Then
\begin{equation}\label{eq:perturb-full}
 X'+X\le C J(t) X+C X^2+C L\big(\norm{w}_{H^3}
                                      +\norm{u_w}_{H^3}\big).
\end{equation}
For transport by $v$, the undifferentiated velocity cancels.
In a commutator of order $q\ge2$ with $j$ derivatives on $v$,
use exponents $2(q-1)/(j-1)$ and $2(q-1)/(q-j)$, interpreting
a zero denominator as infinity. Interpolating gradients between
$L^\infty$ and $H^{q-1}$ gives the sum of the endpoint bounds
$\norm{\nabla v}_\infty X$ and $\norm{v}_{H^6}\norm{\nabla w}_\infty$.
At order one the first bound suffices.
For $u_w\cdot\nabla h$ the product estimate uses
$\norm{u_w}_\infty\norm{h}_{H^7}$ and
$\norm{u_w}_{H^6}\norm{\nabla h}_\infty$. The quadratic
transport costs $C X^2$. This proves \eqref{eq:perturb-full}
by Sobolev embedding and the Sobolev multiplier bound for
$\mathcal R$.

Interpolation and Young's inequality bound the final term by
$X/4+C L^2\norm{w}_2$. While $C X\le1/4$, integration yields
$X(t)\le C' L^2 e^{C'I-t/2} X(0)$. Norms at zero can be treated by
regularization. The claimed bound on $X(0)$ closes this estimate
and gives continuation.

\begin{proof}[Proof of Theorem~\ref{thm:moving}]
After viscosity normalization truncate $F$ to $|j|+|m|\le K$
and take $r_0=b K^{\gamma-1}$ with $b>0$ small and $2b\le a/2$.
On that support $2r_0 u\le a u^\gamma/2$ for $u=|j|+|m|$,
so the bound on $\mathcal F_{r_0}$ is uniform. If
$|A|/\nu\le c K^{\beta+\gamma-1}$, reduce $c$ to apply
Proposition~\ref{prop:small-radius} to the normalized datum
with the truncated shape. Its solution satisfies
\[
            I\le C_* c K^\gamma,\qquad L\le C_*'(1+K)^{C_*'},
\]
with constants independent of $c\le1$.
The discarded part of the normalized datum has $H^6$ norm
at most $C c(1+K)^7e^{-aK^\gamma/2}$ by absolute summation of
the remaining exponential with six polynomial weights.
Add the allowed extra perturbation. To meet the preceding
stability condition, first take $c$ so small that $C C_* c<a/4$
in the exponential, and then use boundedness of a fixed polynomial
times $e^{-aK^\gamma/4}$. This proves the theorem.
\end{proof}

For any fixed smooth profile one obtains the smaller range
$|A|\le c_F\nu K^{\beta-1}\log(2K)$ without the Gevrey hypothesis.
In the same proof take $r_0=b\log(2K)/K$. For $2\le u\le K$,
$r_0 u\le b\log(2u)$ since $\log(2u)/u$ is decreasing there.
The analytic norm of the truncation now costs only a polynomial
weight, $e^{CI}$ costs a fixed power of $K$, and the discarded
tail decays faster than any power. At a fixed strict power the
amplitude on this last scale tends to zero, even though
$|A|K^{1-\beta}/\nu$ can grow logarithmically.

%% file: sheet.tex
\section{A strict obstruction for affine profiles}\label{sec:profile}

This section concerns the plane. Its conclusion is independent of
the periodic estimates. Write $c=1/\beta$ and $p=c-1$.
With $\tau=T-t$, $X=(x-x_c(t))/\tau^c$, the substitution
$\theta(t,x)=\theta_*+\tau^p\Theta(X)$ gives the dilation term
$-p\Theta+cX\cdot\nabla\Theta$ after division by $\tau^{p-1}$.
If $x_c'=u(t,x_c)$, the transport uses the velocity difference
$U(X)-U(0)$. Indeed $p-c=-1$ and $c\beta=1$.
This calculation uses a constant $\theta_*$. Taking the value at the
moving center instead adds $\tau^{1-p}\theta_*'(t)$ to the left,
equal to $-\nu\Lambda^\beta\Theta(0)$ when the dissipation is
defined there. In the class below both the scalar and the velocity
vanish at the center and the fractional derivative vanishes there too.

\subsection{Normalization}
Consider a scalar and stream of the form
\begin{equation}\label{eq:sheet-pair}
 \Theta(x,y)=xyF(ye_1),\qquad \Psi(x,y)=xyG(ye_1),\qquad
 U=J\nabla\Psi .
\end{equation}
Here $e_1$ is a unit vector in $\R^3$.
The dependence on $x$ is affine and $F$ is radial. Such profiles
can grow linearly in $x$ at fixed $y$. They serve as a test for
one proposed local geometry. We impose a normalization since
the unqualified convolution for the stream need not converge.

Let $V(z,Y),H(z,Y)$ be continuous for $z\ge0$, $Y\in\R^3$,
harmonic in the open half-space, and tend uniformly to zero
as $z+|Y|\to\infty$. Assume
\[
 V(0,Y)=F(Y),\qquad H(0,Y)=G(Y),\qquad H_z=-V\quad(z>0).
\]
Assume $F,G\in C^1$, $V$ has a right vertical derivative at each
boundary point, and $V$ is $C^1$ up to the boundary near $(0,0)$.
These hypotheses hold, for example, for
\[
 H=\frac1{(1+z)^2+|Y|^2},\qquad V=2(1+z)H^2 .
\]
Harmonicity follows from the four-dimensional fundamental solution
with pole $(-1,0)$. For the rest of the section assume $F\ge0$.
Comparison gives $V\ge0$, and
$H(z,Y)=\int_z^\infty V(s,Y)\dd s$. Uniqueness in the decaying
class gives radial symmetry in $Y$ for $V$ and hence for $H$.

The harmonic extension in the physical half-space is
$P(z,x,y)=xyV(z,ye_1)$. In fact for any smooth radial $v$,
$\partial_y^2(yv(ye_1))=y(\Delta_3v)(ye_1)$, including at $y=0$.
The extension is unique among continuous extensions harmonic
for $z>0$, bounded by $C|xy|$ and of size $o(|xy|)$ as
$z+|y|\to\infty$ uniformly in $x$. To see this, let $W$ be a
difference with zero boundary values. For $\eta>0$ choose $R$
so that $|W|\le\eta|xy|$ outside $0\le z\le R$, $|y|\le R$.
On each quadrant compare both signs of $W$ with
\[
 \eta|xy|+\epsilon(x^2+R^2-z^2)
\]
on this box truncated at $|x|=L$. The barrier is harmonic on each
open quadrant, dominates on the axes and dominates at $|x|=L$
for $\epsilon L\ge CR$. Let $L\to\infty$, $\epsilon\downarrow0$
and then $\eta\downarrow0$.

Define the physical stream and dissipation by integrating this extension,
\begin{equation}\label{eq:poisson-sheet}
 \Psi=\int_0^\infty P(z,\cdot)\dd z,\qquad
 \Lambda^\beta\Theta=b_\beta\int_0^\infty
      (\Theta-P(z,\cdot))\,\frac{\dd z}{z^{1+\beta}},
 \qquad b_\beta=\frac{\beta}{\Gamma(1-\beta)} .
\end{equation}
Both integrals are absolutely convergent. The first follows from
positivity of $V$ and the formula for $H$, and the second from the
vertical derivative and boundedness at each fixed $(x,y)$. The
normalization can be checked on a Poisson mode $e^{-rz}$ with
$r>0$. Its integral is $r^{-1}$, and integration by parts gives
$b_\beta\int_0^\infty (1-e^{-rz})z^{-1-\beta}\dd z=r^\beta$,
also valid for $r=0$ in the second formula. For background on
the Fourier and semigroup definitions see~\cite{Kwa}. Here
\eqref{eq:poisson-sheet} specifies the extension convention for
the growing profiles themselves.

\subsection{A contact inequality}
Write $D=Y\cdot\nabla_Y$ and
$\mathcal D_\beta F=b_\beta\int_0^\infty(F-V(z,\cdot))z^{-1-\beta}\dd z$.
For \eqref{eq:sheet-pair} the residual of the stationary equation is
\begin{align}
 \mathcal R(x,y)&=-p\Theta+c(x\Theta_x+y\Theta_y)
                 +U\cdot\nabla\Theta+\nu\Lambda^\beta\Theta
                 =xyE(ye_1),\label{eq:sheet-residual}\\
 E&=(1+c)F+(c+G)DF-FDG+\nu\mathcal D_\beta F .\notag
\end{align}
Indeed the nonlinear term divided by $xy$ is
$-(G+DG)F+G(F+DF)$. This cancellation is specific to the
affine dependence on $x$.

\begin{thm}\label{thm:sheet}
Under these assumptions suppose $F$ is nonzero. Put
$m=\max_{\R^3} F/(c+G)$. Then $m>0$, and at every maximizing point
\begin{equation}\label{eq:sheet-gap}
 \mathcal D_\beta F>m^\beta F,\qquad
 \frac{E}{c+G}>(1+c+\nu m^\beta)m .
\end{equation}
There is a $y>0$ with
$\mathcal R(1,y)>(cy+\Psi(1,y))(1+c+\nu m^\beta)m>0$.
Consequently no nonzero member of this class is stationary in
the backward similarity variables.
\end{thm}

\begin{proof}
The denominator is at least $c$ and the quotient tends to zero
at infinity. At a maximizing point $Y$, set $A=c+G(Y)$, so
$F(Y)=mA$. Harmonic comparison with boundary values gives
$V\le m(c+H)$ in the half-space. It follows that
$z\mapsto e^{mz}(c+H(z,Y))$ is nondecreasing. Thus
\[
 B(z)=c+H(z,Y)-Ae^{-mz}\ge0,\qquad
 B'(z)=F(Y)e^{-mz}-V(z,Y).
\]
At zero, $B=0$ and $B'=O(z)$ by the right derivative of $V$.
At infinity $B\to c>0$. The multiplier computation and an integration
by parts give
\[
 \mathcal D_\beta F(Y)-m^\beta F(Y)
   =b_\beta\int_0^\infty B'(z)\frac{\dd z}{z^{1+\beta}}
   =(1+\beta)b_\beta\int_0^\infty B(z)\frac{\dd z}{z^{2+\beta}}>0 .
\]
The first derivatives of $F/(c+G)$ vanish at the maximum, which
cancels the two radial derivative terms in $E$. This proves
\eqref{eq:sheet-gap}. By radial symmetry we can use $y=|Y|$ if
$Y\ne0$. At $Y=0$ the bound on the vertical derivative in a
neighborhood gives continuity of $\mathcal D_\beta F$ by dominated
convergence, so strictness persists at a small positive radius.
\end{proof}

The maximum argument uses the vanishing derivative of a stationary
ratio. In a time-dependent problem the derivative of the denominator
also enters. Moreover an affine sheet on the whole plane with $F$
nonzero has infinite energy. Exclusion here does not settle the
behavior of general bounded SQG flows.

%% file: fisher.tex
\section{Compressive affine slopes}\label{sec:fisher}

We now reverse the sign of the slope in Section~\ref{sec:profile}.
This changes the sign of the nonlinear term in the amplitude equation.
The ratio used there would have denominator $c-G$, which can vanish.
A different argument also treats profiles that evolve in similarity time.

\subsection{Equation and admissibility}
Use $s=-\log(T-t)$, $r=y>0$ and $\xi=\log r$.
Keep $c=1/\beta$ and $p=c-1$. We allow a transverse offset in
each of the fields
\begin{equation}\label{eq:negative-sheet}
 \Theta=-xy f(s,\xi)+h(s,y),\qquad
 \Psi=-xy g(s,\xi)+k(s,y).
\end{equation}
The slope in the fractional derivative is determined by the
Poisson convention~\eqref{eq:poisson-sheet}. Write
$V(z,\xi)$ for the radial value at radius $e^\xi$ and height $z$
of the harmonic extension of the amplitude, suppressing $s$.
Use $H(z,r)$ for the radial stream lift in the ordinary radius.
Thus $V(0,\xi)=f(\xi)$, $H(0,r)=g(\log r)$ and
$-H_z(z,r)=V(z,\log r)$. Write
\[
 J_z(\xi)=\frac{f(\xi)-V(z,\xi)}{z^{1+\beta}},\qquad
 L f=b_\beta\int_0^\infty J_z\dd z .
\]
In the equation one may even use an arbitrary offset $d(s,y)$ in
$-xy L f+d(s,y)$. An offset arising from an actual potential is
a particular case. This flexibility includes a horizontal translation
of the velocity and a spatial constant in the equation. The vertical
velocity of the slope is $-yg$ and vanishes on the axis.

Denote $\partial_\xi$ by a prime. Subtract the equation at $x=0$
from that at $x=1$ at fixed $y>0$ and divide by $-y$. This gives
\begin{equation}\label{eq:slope-res}
 \partial_s f+(1+c)f+(c-g)f'+g'f+\nu L f=0 .
\end{equation}
Indeed $-\Psi_y=x(g+g')-k_y$ and
$\Theta_y=-x(f+f')+h_y$. The term $-p\Theta$ and the dilation
together give $(1+c)f+cf'$. Only first derivatives of $h$ and
the $y$ derivative of $k$ have been used.

Here are explicit sufficient regularity hypotheses. We use smooth
radial lifts as above with $V>0$, and set
\[
 \mathcal I(f)=\int_\R\frac{|f'|^2}{f}\dd\xi
   =\int_0^\infty r\,\frac{|\partial_r F|^2}{F}\dd r,\qquad
 F(r)=f(\log r),\qquad
 \ell_f(w)=2\frac{f'}{f}w'-\left(\frac{f'}{f}\right)^2w .
\]
The first equality on the right identifies the weight as $1/r$
relative to three-dimensional radial volume, up to the surface area.
All integrability requirements below are absolute.
\begin{enumerate}
\item The function $f$ tends to zero at $+\infty$.
The function $g$ has finite limits at both ends and $|f'|^2/f$
tends to zero at both ends. The function $e^{\xi/2}f(\xi)$ is Schwartz.
For a constant $a$, the function
\[
 W(u,\varphi)=e^{-3u/2} r\,[H(z,r)-a],
 \qquad r=e^u\cos\varphi,\quad z=e^u\sin\varphi ,
\]
is Schwartz in $u$ at each $0\le\varphi\le\pi/2$.
The first two angular derivatives are locally dominated in $\varphi$
by integrable functions of $u$, up to the endpoints.
\item Set $A(z,\xi)=V_\xi^2/V$ and $B(z,\xi)=e^{-2\xi}A(z,\xi)$.
For $z\ge0$, $A$ has a common integrable majorant in $\xi$.
The first two $z$ derivatives of $A$ have such majorants locally
at positive heights. At each positive height, $B$ and its first
two $\xi$ derivatives are integrable in $\xi$.
\item For fixed $\xi$, $J_z(\xi)$ is integrable in $z$.
Its $\xi$ derivative is dominated locally in $\xi$ by an integrable
function of $z$. Also $\ell_f(J_z)$ is integrable in $(z,\xi)$.
For evolving profiles we assume smooth dependence on $s$, with
$\ell_f(\partial_s f)$ dominated locally in $s$ by an integrable
function of $\xi$.
\end{enumerate}
In particular these are conditions on the lifts, without a bound on
the size of $g$ relative to $c$.

\begin{thm}\label{thm:fisher}
Let $0<\beta<1$ and $\nu>0$. Under these hypotheses any solution
of \eqref{eq:slope-res} satisfies
\begin{equation}\label{eq:fisher-decay}
 \frac{d}{ds}\mathcal I(f)+(1+c)\mathcal I(f)
    +2\int_\R f'g''\dd\xi+\nu\int_\R\ell_f(L f)\dd\xi=0 .
\end{equation}
Both integrals on the left are nonnegative and $\mathcal I(f)>0$.
There is no stationary profile of this class. There is also no
profile on $-\infty<s<0$ with
$\liminf_{s\to-\infty}\mathcal I(f(s))<\infty$.
\end{thm}

\subsection{The transport pairing}
We first prove the sign of the third term in
\eqref{eq:fisher-decay}. The function $r(H-a)$ is harmonic in
the $(r,z)$ quadrant by the radial equation in three dimensions.
The logarithmic polar coordinates of $W$ give
\begin{equation}\label{eq:sector}
 W_{\varphi\varphi}+(\partial_u+3/2)^2W=0,\qquad
 W_\varphi(u,0)=-e^{u/2}f(u),\qquad W(u,\pi/2)=0 .
\end{equation}
Take the unitary Fourier transform in $u$ with kernel
$(2\pi)^{-1/2}e^{-i\eta u}$.
Set $q=1/2+i\eta$ and $C(u)=e^{u/2}f(u)$.
The ordinary differential equation in $\varphi$ gives
\[
 \wh W(\eta,0)=
    \frac{\tan((q+1)\pi/2)}{q+1}\wh C(\eta) .
\]
The cosine in this quotient never vanishes.
At the lower boundary $W(u,0)=e^{-u/2}(g(u)-a)$.
Consequently $e^{-u/2}g''=(\partial_u+1/2)^2 W(u,0)$, while
$e^{u/2}f'=(\partial_u-1/2)C$. The two weights cancel in the real
pairing. By Plancherel,

\begin{align}
 \int_\R f'g''\dd\xi
 &=\int_\R m(\eta)|\wh C(\eta)|^2\dd\eta,\nonumber\\
 m(\eta)&=\Re\left(-q^3\frac{\tan((q+1)\pi/2)}{q+1}\right)
 =\frac{\eta\sinh(\pi\eta)-\eta^4-\tfrac32\eta^2+\tfrac3{16}}
             {(\tfrac94+\eta^2)\cosh(\pi\eta)} .
 \label{eq:fisher-symbol}
\end{align}
Indeed the tangent equals $(-1+i\sinh(\pi\eta))/\cosh(\pi\eta)$.
For $a_0=|\eta|$, monotonicity and the triple-angle formula give
$\sinh(\pi a_0)\ge 3\sinh(a_0)+4\sinh^3(a_0)\ge 3a_0+4a_0^3$.
Thus $m(\eta)>0$ for every real $\eta$.

\subsection{The dissipation pairing}
Let $D_0=\partial_z^2+e^{-2\xi}(\partial_\xi^2+\partial_\xi)$.
Since $D_0 V=0$, the function $K=e^{-\xi}V_\xi$ satisfies
$D_0 K=2e^{-2\xi}K$. Applying the quotient rule to $B=K^2/V$
gives
\begin{align*}
 A_{zz}+B_{\xi\xi}+B_\xi
 &= e^{2\xi}D_0 B\\
 &=4 B+\frac{2e^{2\xi}}{V}\left(K_z-\frac{K}{V}V_z\right)^2
      +\frac2V\left(K_\xi-\frac{K}{V}V_\xi\right)^2 .
\end{align*}
The last two radial derivative terms on the left integrate to
zero. In fact a function on the line with both it and its derivative
integrable vanishes at both ends. Thus $\int_\R A(z,\xi)\dd\xi$
is convex for $z>0$, continuous at zero and bounded on the half-line.
It is therefore nonincreasing.

For any positive $w$ we have
\[
 \frac{(w')^2}w-\ell_f(w)=w\left(\frac{w'}w-\frac{f'}f\right)^2 .
\]
Apply this to $w=V(z,\cdot)$, use equality at $w=f$, integrate
in $\xi$ and use the monotonicity just proved. This yields
$\int_\R\ell_f(J_z)\dd\xi\ge0$ for almost every $z>0$.
Differentiating under the height integral and using Fubini now
gives the second sign in \eqref{eq:fisher-decay}.

\begin{proof}[Proof of Theorem~\ref{thm:fisher}]
Apply $\ell_f$ to \eqref{eq:slope-res}. The two transport terms
satisfy the pointwise identity
\[
 \ell_f((c-g)f'+g'f)
   =\partial_\xi\left((c-g)\frac{|f'|^2}{f}\right)+2f'g'' .
\]
All other terms in the resulting equation are integrable, including
the last pairing by \eqref{eq:fisher-symbol}. The flux in parentheses
has limit zero at each end. This proves \eqref{eq:fisher-decay}.
A positive function tending to zero at $+\infty$ cannot be constant,
so $\mathcal I(f)>0$. It follows that $e^{(1+c)s}\mathcal I(f(s))$
is positive and nonincreasing. It cannot tend to zero along a sequence
$s_j\to-\infty$. This proves the two exclusions.
\end{proof}

\paragraph{Nonempty hypotheses.}
The pole already used in Section~\ref{sec:profile} verifies the
spatial hypotheses with $a=1$. Indeed put $R=e^\xi$, $b=1+z$
and $D=b^2+R^2$. Then
\[
 V=2b D^{-2},\quad H(z,R)=D^{-1},\quad
 A=32 b R^4 D^{-4},\qquad B=32 b R^2 D^{-4}.
\]
The indicated first and second derivatives of the densities
are bounded by a constant times $e^{-|\xi|}$ uniformly for $b\ge1$,
using $R^2/D,b^2/D\le1$. The same estimates on $V_\xi,V_{\xi z}$
and the identity $f'/f=-4R^2/(1+R^2)$ give

\[
 |\ell_f(J_z)|\lesssim e^{-|\xi|}\min(1,z)z^{-1-\beta}.
\]
Here $V$ and $V_z$ themselves are bounded on $R\le1$ and
$O(1/R)$ on $R\ge1$. These estimates also justify the local
domination for $J_z$ and its derivative.
Finally
\[
 W(u,\varphi)=-\cos\varphi\,
   \frac{2e^{u/2}\sin\varphi+e^{3u/2}}
        {1+2e^u\sin\varphi+e^{2u}} .
\]
On $\sin\varphi\ge-1/2$, the denominator dominates
$(1+e^{2u})/2$. All $u$ derivatives and the first two angular
derivatives decay as $O(e^{-|u|/2})$. The same radial decay holds
for $e^{u/2}f(u)$ and each of its derivatives. At $x=y=1$, the
scalar with zero offset is $-1/2$. Hence the class tested by the
theorem contains explicit nonzero inputs.

The affine assumption is essential in deriving the one-dimensional
transport pairing. More generally the differentiated horizontal
dependence may generate new terms of either sign. Moreover, a
nonzero affine slope on the entire plane is incompatible with a
bounded scalar. The calculation gives a restriction on a proposed
local model and does not furnish a singular datum.

%% file: odd.tex
\section{Comparison on a periodic half strip}\label{sec:odd}

The sign of a scalar transported with dissipation cannot in
general be read off from its initial value on a particle.
Odd symmetry gives a useful replacement on one half of a period.
For comparison with antisymmetric supersolutions of fractional
reaction--diffusion equations see Jarohs and Weth~\cite[Section 2]{JW}.
Here reflection acts on the active velocity as well. We give the
argument using the periodic resolvent.

\begin{prop}\label{prop:odd}
Let $0<\beta\le1$ and let $\theta$ be a smooth periodic solution
on $[0,S]$. If its datum $\varphi$ is odd in $y=x_2$, then
$\theta$ stays odd in $y$. Fix any $\sigma\in\R$ and any real
differentiable function $B$ on $[0,S]$, with one-sided derivatives
at the endpoints. Suppose
\begin{align}
 \sigma\varphi(x,y)&\le B(0)\sin y &&(0\le y\le\pi),\nonumber\\
 -u_2(t,x,y)B(t)\cos y&\le (B'(t)+\nu B(t))\sin y
                  &&(0< y<\pi,\quad 0\le t\le S).
                                             \label{eq:oddtest}
\end{align}
Then $\sigma\theta(t,x,y)\le B(t)\sin y$ for $0\le y\le\pi$
throughout $[0,S]$.
\end{prop}

\begin{proof}
Let $D(x,y)=(x,-y)$. The velocity of $-\theta(t,Dz)$ is
$D u(t,Dz)$ because $JD=-DJ$. Reflection commutes with
$\Lambda^\beta$, so uniqueness gives oddness. In particular the
scalar vanishes at $y=0,\pi$ and so does the normal velocity.

For any smooth odd scalar $h$ with a positive maximum $M$ on
the closed half strip, let $z$ be a point attaining it.
Set $g_\lambda=(\lambda-\Delta)^{-1}h$ for $\lambda>0$.
The function $g_\lambda$ is odd with zero boundary values.
At a positive maximum of $g_\lambda$, the Laplacian is
nonpositive, so $\lambda g_\lambda\le M$ everywhere on the
half strip. Thus
\[
 \Lambda^\beta h(z)
   =\frac{\sin(\pi\beta/2)}{\pi}
           \int_0^\infty
        \lambda^{\beta/2-1}(h(z)-\lambda g_\lambda(z))\dd\lambda
   \ge0 .
\]
Indeed each Fourier mode contributes the integral of
$\lambda^{\beta/2-1}|k|^2/(\lambda+|k|^2)$, which gives the
multiplier after normalization. Absolute convergence follows
from rapid decay.

Put $h=\sigma\theta-B(t)\sin y$. Since $\Lambda^\beta\sin y=\sin y$,
\eqref{eq:oddtest} gives
$\partial_t h+u\cdot\nabla h+\nu\Lambda^\beta h\le0$
on the interior of the half strip. A positive space-time maximum
of $h-\epsilon t$ would occur at a positive time and an interior
spatial point, where $\partial_t h\ge\epsilon$,
$\nabla h=0$ and $\Lambda^\beta h\ge0$. This is impossible,
also at $S$ by the left derivative. Send $\epsilon$ to zero.
\end{proof}

Taking $\sigma=-1$ and $B=0$ preserves nonnegativity on the
half strip. Applying both signs with
$B(t)=A\exp(K(t)-\nu t)$ gives
\[
 |\theta(t,x,y)|\le A e^{K(t)-\nu t}\sin y
\]
whenever $A\ge0$, $K(0)=0$, $|\varphi|\le A\sin y$ on this
half strip and $-u_2\cos y\le K'(t)\sin y$ in its interior.
This is a bound in terms of a specified component of the actual
velocity. The estimate gives no a priori control of $K$ up to
a putative singular time.

%% file: directed.tex
\section{A test using signed transfers}\label{sec:directed}

Section~\ref{sec:transfer} used absolute values after permutation.
Here we keep the signs, even between different triads.
For the three modal coupling coefficients see
Tran, Dritschel and Scott~\cite[(17)]{TDS} with their parameter
equal to one. We use the orientation of \eqref{eq:ode} throughout.
The rate below allocates the change in a weighted quadratic form
to its two larger frequencies. It need not equal the rate of change
of either individual Fourier modulus.

Write $W(x)=(1+x)^6$, $e_k=W(|k|)|a_k|^2$ and $E=E[W]$.
For $p+q+l=0$ put $x=|p|$, $y=|q|$, $z=|l|$ and
$d=(p\wedge q)\Re(a_p a_q a_l)$. Set
\[
 D(x,y,z)=W(z)(x^{-1}-y^{-1})+W(x)(y^{-1}-z^{-1})
                     +W(y)(z^{-1}-x^{-1}).
\]
Define $J_{pq}=D(x,y,z)d/(e_q+e_l)$ if $0<x<\min(y,z)$
and $e_q+e_l>0$. In all other cases set $J_{pq}=0$.
In particular we never evaluate $D$ at a zero length. Put
\[
 R_q(N,t)=\sum_{|p|>N} J_{pq}(a(t)),\qquad M=\norm{\theta_0}_2^2,
 \qquad K(N)=24N_+(2N_++1)\sqrt M,
\]
where $N_+=\max(N,0)$. The rows will be absolutely convergent.

\begin{thm}\label{thm:net}
Let $0<\beta\le1$. Suppose a solution is smooth through every
time strictly below $T\in(0,\infty)$. Then $T$ is its first loss
of smoothness if and only if the following assertion holds.
For every $s<T$, $c<1$ and $B\in\R$, there is a single
$t\in(\max(0,s),T)$ such that for \emph{every} $N\in\R$ and
$L\ge0$ satisfying
\begin{equation}\label{eq:net-budget}
 K(N)+L\le B+c/(T-t)
\end{equation}
there is a mode $q$ with
\begin{equation}\label{eq:net}
 |q|>N,\qquad R_q(N,t)>\nu |q|^\beta+L.
\end{equation}
In particular a first loss forces \eqref{eq:net} arbitrarily late with
\[
 N=\big[288(1+\sqrt M)(T-t)\big]^{-1/2},\qquad
 L=1/[4(T-t)] .
\]
\end{thm}

\begin{proof}
First, $J_{pq}=J_{pl}$ and
\begin{equation}\label{eq:net-work}
 F[W]=\sum_q e_q R_q(0,t),\qquad
 |J_{pq}|\le24x|a_p| .
\end{equation}
Indeed, the six permutations in \eqref{eq:ode} give
$D(x,y,z)d$, which is invariant under permutation. Ties give
zero. Restricting to the uniquely shortest $p$ counts two of the
six orders, so $\sum_{p,q}(e_q+e_l)J_{pq}=2F[W]$.
Exchange $q$ and $l$ to get the identity. If $e_q+e_l=0$, both
amplitudes vanish and the original summand is zero as well.

For the bound suppose $0<x<y\le z$. Direct multiplication gives
\[
 xyzD=z(y-x)(W(z)-W(y))-x(z-y)(W(y)-W(x)).
\]
By convexity of $W$ this lies between zero and
$6z(y-x)(z-y)(1+z)^5$. Use $z\le2y$ and the quadratic inequality
\[
 z(1+z)^5 |a_q||a_l|
 \le8(1+y)^3(1+z)^3|a_q||a_l|\le4(e_q+e_l).
\]
Thus, whenever $a_qa_l\ne0$,
\begin{equation}\label{eq:net-window}
 (J_{pq})_+\le
 24\,\frac{y-x}{y}\frac{[(z-y)d]_+}{xz|a_q||a_l|}.
\end{equation}
The same estimate holds for $-J_{pq}$ with $-d$.
Since $z-y\le x$ and $|p\wedge q|\le xy$, this proves
\eqref{eq:net-work}, including summability against either
recipient energy. A positive row requires a noncollinear triad
of three distinct lengths with $(z-y)d>0$.

The omitted low terms cost at most $K(N)$ in any row, by
Cauchy--Schwarz, the count of at most $(2N_++1)^2$ lattice
points in the disk and the mass balance. Therefore, at any time
when \eqref{eq:net} fails for a given pair $N,L$,
\begin{equation}\label{eq:net-gron}
 \frac{E'}{2}=\sum_q e_q\big(R_q(0,t)-\nu|q|^\beta\big)
                  \le (K(N)+L) E .
\end{equation}
Here $R_q(N,t)=0$ if $|q|\le N$.

At a first loss the local estimate of Section~\ref{sec:eq} gives
$E(t)^{1/2}\ge c_0/(T-t)$ for some $c_0>0$.
If $E'/2\le (B+c/(T-t))E$ on a terminal interval, integration
gives $E^{1/2}=O((T-t)^{-c})$, a contradiction. At a time of
strict reverse inequality, \eqref{eq:net-gron} proves the simultaneous
claim. For $B=0$, $c=1/2$ and the displayed choice of $N,L$,
one has $N\ge1$ sufficiently late and $K(N)\le72N^2\sqrt M\le L$.
Conversely, smooth extension gives a uniform bound for
$24\sum_p |p||a_p|$ through $T$. By uniqueness the extended
path agrees at all earlier times. Taking $c=0$, $N=0$ and $L=B$
larger than that bound contradicts \eqref{eq:net}.
\end{proof}

The same calculation gives an integral test. On any terminal
interval, suppose that at each time there is a cutoff $N$ and an
excess $L\ge0$ for which \eqref{eq:net} fails and
$K(N)+L\le B+H'(t)$, where $H$ is differentiable.
Then a first loss forces $H(t)\ge-\log(T-t)-C$ sufficiently late.
Indeed, $\log E-2Bt-2H$ is nonincreasing. The argument needs no
differentiability of a modal phase at a zero.

\subsection{Selecting a cutoff within a prescribed band}

The preceding proof selects a time before choosing the cutoff.
By allowing some freedom within a factor of two in the cutoff we
can reach the reciprocal transport scale. Let $P_j$ be a smooth
homogeneous dyadic partition on the nonzero frequencies, at
lengths $j=1,2,4,\ldots$, with supports in $[j/2,2j]$. The lowest
piece is chosen smooth and zero near the origin. Suppose
\begin{equation}\label{eq:net-A}
  \sup_{0\le t<T}\sup_j j^\alpha\norm{P_j\theta(t)}_\infty\le A,
  \qquad 0\le\alpha<1,\qquad A>0.
\end{equation}
Here $\alpha$ measures the regularity of the scalar.
The choice $\alpha=0$ is unconditional by the maximum principle
and the uniform kernel bound for $P_j$.

\begin{thm}\label{thm:transport-rate}
If $T$ is a first loss under \eqref{eq:net-A}, let
$0<c<\mu=(2-\alpha)/(1-\alpha)$. There is a constant
$\delta>0$ depending only on $c,\alpha$ and the partition
such that at arbitrarily late times $t<T$, for every
\[
 1\le n\le \left(\frac{\delta}{A(T-t)}\right)^{1/(1-\alpha)}
\]
some $N\in[n,2n]$ and some $q$ satisfy \eqref{eq:net} with
$L=c/(T-t)$. In particular the smallest frequency in a positive
contribution can be forced above a constant times $(T-t)^{-1}$
without any regularity hypothesis beyond smoothness before $T$.
\end{thm}

We need cancellation in an average over the cutoff interval.
Fix a smooth nondecreasing $m$ with $m=0$ below one and $m=1$
above two. At a fixed smooth time put
\[
 F_n=\int_1^2\sum_q e_q R_q(un,t)\,m'(u)\dd u .
\]
By \eqref{eq:net-work} and symmetry, $F[W]-F_n$ is given by the
full sixfold average, with multiplier
\begin{equation}\label{eq:min-mult}
 (p\wedge q)D(x,y,z)\big[1-m(\min(x,y,z)/n)\big]
\end{equation}
against $\Re(a_pa_qa_l)$. In particular
\begin{equation}\label{eq:net-low}
 |F[W]-F_n|\le C_\alpha A n^{1-\alpha} E .
\end{equation}

\begin{proof}[Proof of \eqref{eq:net-low}]
Localize all three inputs at dyadic frequencies. Write $j$ for the
smallest dyadic label and $k$ for the largest. The remaining label
is comparable to $k$ by the triangle inequality and $j\le4n$ for
a nonzero multiplier. We show that for each such triple the
absolute value of its contribution is bounded by
\begin{equation}\label{eq:net-local}
 C j k^6 \norm{P_j\theta}_\infty
      \norm{P_k\theta}_2\norm{P_{k'}\theta}_2,\qquad k'\simeq k.
\end{equation}
By permutation take the first input at $j$ and the second at $k$.
Insert slightly enlarged smooth annular cutoffs equal to one
on the three supports. In the variables $\xi=p/j,\eta=q/k$
it suffices that the symbol divided by $jk^6$ have an inverse
Fourier transform bounded in $L^1(\R^4)$ uniformly. Indeed its
Fourier representation yields the integral of products of
translations of the first two inputs and the third input,
to which H\"older's inequality applies on the torus.

If $j\ll k$, then $x$ is the unique smallest radius. All derivatives
of the normalized symbol are uniformly bounded. To see this put
$\lambda=j/k$ and write
\[
 D=(W(z)-W(y))/x+(W(x)-W(z))/y+(W(y)-W(x))/z .
\]
After division by $k^6$, the first difference in parentheses is
$\lambda$ times a uniformly smooth function. This follows by
integrating the first derivative of $(k^{-1}+|\cdot|)^6$
between $\eta$ and $\eta+\lambda\xi$, away from zero.
The wedge contributes $jk$. The cutoff is smooth in $\xi$,
with $j/n\le4$. The desired kernel bound follows by integration
by parts.

For comparable labels there are finitely many ratios $j/k,k'/k$.
The normalized symbol is compactly supported and uniformly smooth
on each piece cut out by the three pairwise equalities of lengths.
Although the minimum has corners, $D$ vanishes on each of the
interfaces. The symbol and its first derivatives therefore agree
there. Its weak second derivatives are bounded and piecewise
Lipschitz. To see the resulting gain in Sobolev order, note that
each equality is a smooth hypersurface on the enlarged annuli.
For instance the squared lengths $|\eta|^2$ and
$|\eta+\lambda\xi|^2$ have difference with nonzero $\xi$-gradient
there. The other two checks use the $\eta$-gradient or the
$\xi$-gradient in the same way. The union of the $h$-neighborhoods
has volume $O(h)$. Translating a second derivative by a vector of
length $h\le1$ thus costs $O(h^{1/2})$ in $L^2$. The fractional
difference formula gives a uniform $H^{2+\eps}(\R^4)$ bound for
$0<\eps<1/2$. By Cauchy--Schwarz this yields the required
$L^1$ bound on the inverse transform, since $2+\eps>4/2$.
This proves \eqref{eq:net-local}. Sum over the comparable large
labels by Cauchy--Schwarz and finite overlap, then use
$\sum_{j\le4n} j^{1-\alpha}\le C_\alpha n^{1-\alpha}$
over dyadic $j$ to get \eqref{eq:net-low}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transport-rate}]
By \eqref{eq:net-work} and Cauchy--Schwarz,
\[
 |F_n|\le 24 E\sum_{|p|>n}|p||a_p|\le C n^{-1} E^{3/2},
\]
since $\sum_{|p|>n}|p|^{-4}\lesssim n^{-2}$. Let $Y=\sqrt E$.
At a first loss $Y\to\infty$, so we may put
$n=(Y/A)^{1/(2-\alpha)}\ge1$ sufficiently late. Dropping
dissipation and using \eqref{eq:net-low} gives
\[
 Y'\le C_\alpha A^{1-1/\mu}Y^{1+1/\mu}.
\]
Integrating the inequality for $Y^{-1/\mu}$ up to $T$ yields
$Y(t)\ge c_\alpha A^{1-\mu}(T-t)^{-\mu}$.
Fix $c<c'<\mu$. As in Theorem~\ref{thm:net}, there are
arbitrarily late times when $E'/2>c'E/(T-t)$.
At any such time, for every $n$ in the stated range,
\[
 F_n-\nu\sum_q |q|^\beta e_q> c E/(T-t)
\]
if $C_\alpha\delta<c'-c$. Averaging first over $u$ and then
over $q$ with weights $e_q/E$ gives \eqref{eq:net} for some
$N=un$ and $q$. A contributing row necessarily has $|q|>N$.
\end{proof}

The cutoff may depend on $n$. The argument estimates an average
of signed transfers before selecting that cutoff. No uniform
$L^\infty$ bound for sharp disk projections is used.

\subsection{Large excess on a global trajectory}

\begin{prop}\label{prop:net-example}
For any $\nu>0$, $0<\beta\le1$ and $L>0$ there is a global
smooth solution for which $R_{(0,2)}(0,t)>\nu 2^\beta+L$ for
all sufficiently small positive times.
\end{prop}
\begin{proof}
We take a scalar multiple of the inviscid initial polynomial
of Kiselev and Nazarov~\cite[Section~2, after (3)]{KN}.
Set $p=(1,0)$, $q=(0,2)$, $l=-p-q$ and take coefficients $a_{\pm p}=b$,
$a_{\pm q}=a_{\pm l}=\eta$, zero elsewhere. For $\eta\ne0$,
only $p$ contributes to $R_q(0,0)$. Direct substitution gives
\[
 R_q(0,0)=\frac{522\sqrt5-818}{1305+256\sqrt5}\,b .
\]
Choose $b>0$ large enough for the desired strict inequality.
For any such $b$, Theorem~\ref{thm:global} gives global existence
for all sufficiently small $\eta>0$. Indeed, take $B$ small, then
a fixed large parameter in \eqref{eq:small} covering $|\eta|\le1$.
The initial excess and all the capped quantities $\Y_N$ are
$O(\eta^2)$ uniformly in $N$.
Finally the row contains only finitely many possible inputs
$|p'|<|q|$. All denominators at active lengths stay positive near
time zero because $a_q(0)\ne0$. This proves persistence on a
positive interval. At $\eta=0$ the row vanishes, so for $b\ne0$
it is discontinuous as a function of the datum there.
\end{proof}

%% file: shear.tex
\section{Stability and growth near a decaying shear}\label{sec:shear}

Here we show that even the time integral of the positive excess
in Section~\ref{sec:directed} can be large on a global solution.
An estimate adapted to a single shear allows the perturbation
to be large enough to produce growth in the full $H^3$ norm.
We give the stability argument first.

\subsection{A weight constant on a frequency interval}

Write the Fourier index as $j=(k,n)$. Let $v=v^x(x)+v^y(y)$
be the projection of $\theta$ to the unit shell and let
$f=\theta-v$. For $0<h\le1/4$ put
\[
 \rho_j=\max\{1,|n|,h|k|\},\qquad D_j=1-|j|^{-1}\quad(j\ne0).
\]
We use $D_0=0$. For an integer $m\ge3$ set
\[
 H=\sum D_j\rho_j^{2m}|\wh f_j|^2,\qquad
 Z=\sum D_j\rho_j^{2m}|j|^\beta|\wh f_j|^2.
\]
On the support of $\wh f$, $1-1/\sqrt2\le D_j\le1$.
Throughout this section $0<\beta<1$ and $\nu>0$.

\begin{thm}\label{thm:shear-stable}
Let $A\ge\norm{\theta_0}_2$ and $A h^{1+\beta}\le c_m\nu$
for a sufficiently small $c_m>0$. Each of the following conditions
implies global smooth existence and $H(t)\le H(0)e^{-\nu t}$.
\begin{enumerate}
\item The initial scalar is $\pi$-periodic in $y$ and
$H(0)^{1/2}\le c_m\nu h^{3/2-\beta}$.
\item The initial scalar has $\norm{v^y(0)}_2\le c_m\nu h^{1-\beta}$
and $H(0)^{1/2}\le c_m\nu h^2$.
\end{enumerate}
\end{thm}

In the second part the Fourier support is unrestricted. For
$A/\nu$ large one can take $h$ a fixed small multiple of
$(\nu/A)^{1/(1+\beta)}$. For perturbations with fixed low
frequencies the exponent of $\nu/A$ in the second tail threshold
is then $2/(1+\beta)$, compared with $2/\beta-1$ in
\eqref{eq:excess} when $B$ is proportional to $\nu$ and the
scale is chosen by \eqref{eq:small}. The improvement uses the
assumption on the other unit mode.

\begin{proof}
Let $D$ be the multiplier with symbol $D_j$ and $U_g$ the velocity
generated by $g$. The unit shell has zero self-interaction.
Since $\Lambda^{-1}v=v$, the two cross terms in the transport
combine into $U_v\cdot\nabla Df$. We claim
\begin{equation}\label{eq:shear-H}
 \tfrac12 H'+\nu Z\le C_m\big(
 Ah^{1+\beta}+\norm{v^y}_2 h^{\beta-1}
          +h^{\beta-3/2}\sqrt H\big) Z .
\end{equation}
The projections to the complement of the unit modes disappear
when testing against the weighted tail.

For the term $(v^x)'\partial_y Df$, pair the contributions of a
frequency $j=(k,n)$ and its neighbor $j'=(k\pm1,n)$ by skew
symmetry. The weight difference divided by the product of
the two square roots satisfies
\[
 \frac{|\rho_j^{2m}-\rho_{j'}^{2m}|}{\rho_j^m\rho_{j'}^m}
       \le C_m h/\rho_j .
\]
It vanishes unless both horizontal lengths are at least $1/(2h)$.
The derivative costs $|n|\le\rho_j$. Thus the cross contribution
is bounded by $C_m A h^{1+\beta} Z$ by Cauchy--Schwarz.
For the $v^y$ term the shift is vertical and the relative
difference costs $C_m/\rho_j$. Here
$|k|/\rho_j\le C h^{\beta-1}|j|^\beta$, and neighboring
nonzero lengths are comparable. This proves the two linear bounds.

For the quadratic term in $f$, write $a_j=\wh f_j$ temporarily.
We use
\[
  \sum_j\rho_j |a_j|\le C_m h^{-1/2}\sqrt H,\qquad
  \sum_j\rho_j |j|^{\beta/2}|a_j|\le C_m h^{-1/2}\sqrt Z .
\]
Indeed, $\rho_j\simeq1+|n|+h|k|$ and
$\sum_j \rho_j^{-2(m-1)}\le C_m/h$ by summing first in $k$.
Split the testing factor $D$ into its two terms.
For the inverse-length term the inequality
$|p\wedge q|/|p|\le|p+q|$ removes the derivative.
As $\rho_{p+q}^m\le C_m(\rho_p^m+\rho_q^m)$, convolution with
one $\ell^1$ and two $\ell^2$ factors bounds this term by
$C_m h^{-1/2}H^{3/2}$.

For the identity term commute $\rho^m$ through the divergence-free
transport, whose uncommuted part integrates to zero. After taking
out the output factor $\rho_j^m|a_j|$, $j=p+q$, the remaining
coefficient is at most
\begin{align*}
 |q|\,|\rho_j^m-\rho_q^m|
 &\le C_m |q|\rho_p(\rho_p^{m-1}+\rho_q^{m-1})\\
 &\le C_m h^{\beta-1}|q|^\beta
       (\rho_p^m\rho_q+\rho_p\rho_q^m).
\end{align*}
We used $h|q|\le C\rho_q$ and $\rho_q\ge1$.
Now $|q|^\beta\le |q|^{\beta/2}(|p|^{\beta/2}+|j|^{\beta/2})$.
Two different legs receive the two half-derivatives of order
$\beta/2$. Put the leg carrying a single power of $\rho$
in $\ell^1$ and the two others in $\ell^2$.
This costs $C_m h^{\beta-3/2}\sqrt H Z$.
As $Z\ge H$ and $h\le1$, this proves \eqref{eq:shear-H}.

In the first case $\pi$-periodicity persists by uniqueness,
so $v^y=0$. In the second case, the excess balance gives
$\norm{f(t)}_2\le C\sqrt{H(0)}e^{-\nu t}$.
At any unit output the bilinear symbol has modulus at most one.
Using the vanishing self-interaction of $v$ and Cauchy--Schwarz
in the convolution gives
\[
 \norm{v^y(t)}_2\le \norm{v^y(0)}_2+C A\sqrt{H(0)}/\nu .
\]
Since $Ah^{1+\beta}\le c_m\nu$, the second term is at most
$C c_m^2\nu h^{1-\beta}$.
In either case, while $\sqrt H\le 2c_m\nu h^{3/2-\beta}$,
the right hand side of \eqref{eq:shear-H} is at most $\nu Z/2$.
Continuity gives the claimed estimate throughout the smooth
lifespan. For fixed $h>0$ this bounds the $H^3$ norm and proves
continuation.
\end{proof}

\subsection{Explicit thresholds and initial increase}

At $m=3$ the following quantitative form also includes
$\beta=1$. Write $a_j=\wh\theta(j)$, $M_0=\M(a(0))$ and
$E_0^*=\mathcal E(a(0))$ as in Section~\ref{sec:global}.
Let $Y_0$ bound $|a_{(0,\pm1)}(0)|$. Set
\[
   Y=Y_0+\frac{\sqrt{M_0 E_0^*}}{\nu}.
\]
If the datum is $\pi$-periodic in $y$, we may take $Y=0$ instead.

\begin{thm}\label{thm:shear-explicit}
Suppose $0<\beta\le1$, $0<h\le1/4$ and $A\ge\sqrt{M_0}$. If
\begin{equation}\label{eq:shear-small}
 2^{24}\left(A h^{1+\beta}+Y h^{\beta-1}
                         + h^{\beta-3/2}\sqrt{H(0)}\right)\le\nu ,
\end{equation}
then the solution is global and $H(t)\le e^{-\nu t}H(0)$.
\end{thm}
\begin{proof}
At any unit output $j$ the advective forcing has modulus at most
$4\sqrt{\M(a(t))\mathcal E(a(t))}$. Indeed each contributing pair
contains at least one mode off the unit shell, the symbol is bounded
by one and $\norm f_2^2\le4\mathcal E(a(t))$. Both quadratic
functionals decay at least as fast as $e^{-2\nu t}$ by their
balances. Variation of constants gives
\[
  |a_j(t)-e^{-\nu t}a_j(0)|
     \le \frac{4\sqrt{M_0 E_0^*}}{\nu}
                       e^{-\nu t}(1-e^{-\nu t})
     \le\frac{\sqrt{M_0 E_0^*}}{\nu}.
\]
Thus $Y$ bounds each transverse unit coefficient for all smooth times.

For neighboring values $x,y$ of $\rho$ we have
$\max(x,y)\le2\min(x,y)$, so
$|x^6-y^6|/(x^3y^3)\le48|x-y|/\max(x,y)$.
With two neighbors per direction, the linear bounds in
\eqref{eq:shear-H} cost at most
$256(Ah^{1+\beta}+Y h^{\beta-1})Z$, using the individual
coefficient bound $Y$. Layer integration of
$\#\{j:\rho_j\le t\}\le9t^2/h$ for $t\ge1$ gives
$\sum\rho_j^{-4}\le18/h$. Thus the two $\ell^1$ bounds use
$9h^{-1/2}$, and the corresponding weighted $\ell^2$ bounds
use $2$ as a multiplier of $\sqrt H$ or $\sqrt Z$.
The inverse-length term costs at most $8\cdot 9\cdot 4$
times $h^{-1/2}H^{3/2}$. In the commutator use
\[
 |q|\,|\rho_{p+q}^3-\rho_q^3|
 \le 12 h^{\beta-1}|q|^\beta
                  (\rho_p^3\rho_q+\rho_p\rho_q^3)
\]
by $h|q|\le\sqrt2\rho_q$. Splitting $|q|^\beta$ as above
gives four terms, each at cost at most $12\cdot9\cdot4$
times $h^{\beta-3/2}\sqrt H Z$. In particular the total
transfer is at most
\[
  2^{21}\big(A h^{1+\beta}+Y h^{\beta-1}
                         +h^{\beta-3/2}\sqrt H\big)Z.
\]
While $\sqrt H\le2\sqrt{H(0)}$, this is at most $\nu Z/4$.
Continuity and $Z\ge H$ give the result, using the exact
unit-shell heat solution when $H(0)=0$.
\end{proof}

\begin{cor}\label{cor:shear-waves}
For $0<\beta\le1$, $0<h\le1/4$ take
\[
     m_*=\frac{\nu}{2^{30} h^{1+\beta}},\qquad
     d_*=m_*h^{5/2},\qquad
     \theta_0=2m_*\cos x+2d_*\cos(2y).
\]
There is a global smooth solution, and the initially zero mode
$(1,2)$ satisfies $|a_{(1,2)}(t)|>t m_*d_*/2$ for all sufficiently
small $t>0$.
\end{cor}
\begin{proof}
The frequency geometry is a finite part of the example in
\cite[(2.3)--(2.5)]{MY}, with one fast pair and adjusted amplitudes.
Here $A=2m_*$, $Y=0$, $H(0)=64d_*^2$, so \eqref{eq:shear-small}
holds. The initial derivative at $(1,2)$ is $m_*d_*$.
\end{proof}
These data leave the regime of \eqref{eq:small} and
\eqref{eq:excess} as $h\downarrow0$. For every $N>0$,
\[
     (\nu N^\beta)^2 h^{\beta/2}\le
        2^{60}h^2\max(M_0,N^4 E_0^*).
\]
After division by $2^{60}h^2m_*^2$ this follows from
$(Nh^{5/4})^{2\beta}\le\max(1,N^4 h^5)$.
At $N=L$ the earlier regime would bound the maximum on the
right by a constant times $(\nu L^\beta)^2$, which is impossible
when $h$ is sufficiently small.

\begin{prop}\label{prop:shear-rise}
Let $0<\beta\le1$, $h=1/n$ with $n\ge4$ an integer,
$p=(1,0)$ or $(0,1)$, and $\delta=|p_2|$. If $m_*>0$ and
\[
        m_*(3h^{1+\beta}+\delta h^{\beta-1})>2^{20}\nu ,
\]
then for every $\epsilon>0$ a global smooth solution exists
with $|a_p(0)|=m_*$, $M_0\le6m_*^2$,
$|a_{(0,1)}(0)|\le\delta m_*$, $H(0)\le384(m_*\epsilon)^2$
and $H(t)>H(0)$ for all sufficiently small $t>0$.
\end{prop}
\begin{proof}
Take $q=(n,1)$, $r=p+q$. The coefficients at
$\pm p,\pm q,\pm r$ are $m_*,b,b$ respectively, up to an overall
sign, with $0<b\le m_*\min(1,\epsilon)$. All others vanish.
Here $\rho_q=1$ and $\rho_r$ is $1+h$ or $2$ respectively.
The mass and tail bounds follow, and $0<Z(0)\le260 b^2 n^\beta$
since $|q|,|r|\le2n$.
As $p,q$ are independent, the only relations
among the six indices adding to zero are permutations of
$(p,q,-r)$ and its negative. The two orders at output $r$ give
the factor $(p\wedge q) D_q$, and at $q$ the factor
$-(p\wedge q)D_r$. Choosing the overall sign gives
\[
 \tfrac12 H'(0)+\nu Z(0)=
       2m_*b^2|p\wedge q|D_qD_r(\rho_r^6-1).
\]
Both $D$ factors are at least $3/4$. For the horizontal choice
the last difference is at least $6h$ and $|p\wedge q|=1$.
For the vertical one they equal $63$ and $n$. Thus the ratio
of the work to $Z(0)$ is at least
$2^{-20}m_*(3h^{1+\beta}+\delta h^{\beta-1})$.
Finally take $b$ sufficiently small for global existence by
Theorem~\ref{thm:global}. First fix the parameters in
\eqref{eq:small} using $M_0\le6m_*^2$, then use the fixed
support and $b\downarrow0$ for the other two conditions.
The same proof applies at $\beta=1$. This proves the claim.
\end{proof}
The two powers in the unit-mode costs are therefore necessary
up to constants for a uniform monotone estimate of this energy.
The example provides no obstruction to global existence.

\subsection{A perturbation reaching the dissipation scale}

We use the same sinusoidal shear as in the linearization studied
by Li and Zhao~\cite{LZ}, after a rotation and a change of
amplitude. The factor $D$ gives its weighted skew symmetry.
Our purpose here is a lower bound for growth in the full nonlinear
solution while the perturbation is still present.

\begin{thm}\label{thm:shear-growth}
Fix $\nu>0$ and $0<\beta<1$. For $A/\nu$ sufficiently large put
$\kappa=\nu/A$. There are fixed small constants $b,c>0$ such
that the datum
\begin{equation}\label{eq:shear-data}
 \theta_0(x,y)=2A(\sin x+\epsilon\cos(2y)),\qquad
 \epsilon=b\kappa^{5/(2(1+\beta))}
\end{equation}
gives a global smooth solution. Put $S=c\kappa^{-1/(1+\beta)}$.
For fixed $0<c_1<C_1$ chosen in the proof one has
\begin{equation}\label{eq:shear-band}
 \sum_{c_1 S\le|k|\le C_1 S}
    |\wh\theta_{k,2}(S/A)|^2\gtrsim (A\epsilon)^2 .
\end{equation}
Consequently, for every $s>5/2$,
\begin{equation}\label{eq:shear-gain}
 \frac{\norm{\theta(S/A)}_{\dot H^s}}{\norm{\theta_0}_{\dot H^s}}
     \gtrsim_s (A/\nu)^{(s-5/2)/(1+\beta)} .
\end{equation}
The time $S/A$ tends to zero as $A$ tends to infinity.
\end{thm}

\begin{proof}
Take $m=3$, with $3A$ as the mass norm bound in
Theorem~\ref{thm:shear-stable}, and $h=\eta\kappa^{1/(1+\beta)}$.
Choose $\eta>0$ small first. Since
$A\epsilon=b\nu\kappa^{(3/2-\beta)/(1+\beta)}$,
the first case applies for $b$ sufficiently small.
In the time $u=At$ write
\[
 \theta=A(2e^{-\kappa u}\sin x+\epsilon w),\qquad w(0)=2\cos(2y).
\]
Then
\begin{equation}\label{eq:shear-w}
 w_u+2e^{-\kappa u}\cos x\,\partial_y D w+
       \epsilon U_w\cdot\nabla w+\kappa\Lambda^\beta w=0.
\end{equation}
Its $D$-energy $(Dw,w)$ is nonincreasing. The linear transport
is skew in this form and the nonlinear cancellation is the
difference of the two cancellations in \eqref{eq:balances}.
This bounds $w$ in $L^2$ off the unit shell. The only allowed
unit modes $(\pm1,0)$ start at zero and receive no linear
transport. Their nonlinear forcing is bounded by
$C\epsilon\norm w_2^2$. As $\epsilon S\to0$, a continuity
argument gives $\sup_{0\le u\le S}\norm w_2\le C$.

\smallskip
\noindent\emph{Linear growth.}
Let $w^0$ solve $w^0_\sigma+2\cos x\,\partial_y D w^0=0$
with the same initial value. It is supported on $n=\pm2$.
On the line $n=2$ put
\[
 d_k=\sqrt{1-(k^2+4)^{-1/2}},\qquad
 b_k=d_kd_{k+1},\qquad z_k=d_k\wh w^0_{k,2}.
\]
Write $(T_1 z)_k=b_kz_{k+1}$, $J_1=T_1+T_1^*$,
$P_1=i(T_1-T_1^*)$ and $(Xz)_k=kz_k$.
Then $z'=-2iJ_1 z$, $z(0)=d_0\delta_0$.
Both shifts are bounded on each polynomially weighted
$\ell^2$, justifying the following differentiations.
For a time-independent observable $Q$ the derivative of its
expectation is the expectation of $2i[J_1,Q]$.
In particular
\[
 2i[J_1,X]=2P_1,\qquad 2i[J_1,P_1]=4[T_1,T_1^*].
\]
Consequently
\begin{align*}
 \frac{\dd^2}{\dd \sigma^2}\norm{Xz}_2^2
 &=8\left(\norm{P_1z}_2^2+
       2\sum_k k(b_k^2-b_{k-1}^2)|z_k|^2\right)
 \ge 16 b_0^2\norm z_2^2 .
\end{align*}
Here the diagonal sum is nonnegative by monotonicity in $|k|$.
Moreover $J_1^2+P_1^2=2(T_1T_1^*+T_1^*T_1)\ge4b_0^2 I$
and $\norm{J_1z}_2^2=2b_0^2\norm z_2^2$ by conservation
and the initial value.

The first derivative vanishes at zero. Thus
$\norm{Xz}_2^2\gtrsim\sigma^2$. Commuting $X$ and $X^2$ through
the equation also gives $\norm{X^j z}_2\lesssim (1+\sigma)^j$
for $j=1,2$, since $[X^j,T_1]$ and $[X^j,T_1^*]$ are shifts
with coefficients of growth at most $j-1$. For
$S/2\le\sigma\le S$ the second moment from $|k|<c_1 S$
is at most $C c_1^2 S^2$ and that from $|k|>C_1 S$ is at most
$C S^2/C_1^2$ by the fourth moment bound. Choosing the constants
in this order gives a fixed positive lower bound on the mass
in the intervening band.

\smallskip
\noindent\emph{Comparison in the full equation.}
Use the exact clock $\sigma(u)=\int_0^u e^{-\kappa v}\dd v$
and set $\widetilde w(u)=w^0(\sigma(u))$.
For small $\kappa$, $\sigma(S)\in[S/2,S]$.
The preceding moment estimates and interpolation imply
\[
 \norm{\Lambda^\beta D\widetilde w}_2\le C(1+u)^\beta,\qquad
 \norm{\nabla D\widetilde w}_\infty\le C(1+u)^{3/2}.
\]
For the latter, sum the absolute differentiated coefficients on
the two lines. Below $1+u$ use Cauchy--Schwarz and the $L^2$ norm.
Above $1+u$ the factor from the sum of $k^{-2}$ is $O((1+u)^{-1/2})$
and the second derivative costs $O((1+u)^2)$.

The two linear transports cancel in the derivative of
$(Dw,\widetilde w)$. Move dissipation onto $D\widetilde w$
and integrate the nonlinear term by parts, estimating $w$ and
$U_w$ in $L^2$. This gives
\[
 \left|\frac{\dd}{\dd u}(Dw,\widetilde w)\right|
 \le C\big(\kappa(1+u)^\beta+\epsilon(1+u)^{3/2}\big).
\]
The initial values agree, $\widetilde w$ conserves its $D$-energy
and $w$ can only lose it. Thus at time $S$,
\[
 (D(w-\widetilde w),w-\widetilde w)
 \le C(\kappa S^{1+\beta}+\epsilon S^{5/2})
 = C(c^{1+\beta}+b c^{5/2}).
\]
Take $c$ sufficiently small. As $D\ge1/2$ on $n=2$, the lower
bound on band mass survives. This gives \eqref{eq:shear-band}.
Multiplication by the frequency weight proves \eqref{eq:shear-gain}.
\end{proof}

\subsection{An arbitrarily large accumulated excess}

Set
\[
 \Phi_N(t)=\sup_{q\ne0}\big[R_q(N,t)-\nu|q|^\beta\big]_+ .
\]
This is Borel. Each row is a finite sum of Borel functions, with
the prescribed convention at zero, and the supremum is countable.
On a closed interval of smooth existence $\Phi_N$ is bounded by
\eqref{eq:net-work}, uniformly in $N$. At a first loss, the
integrated inequality \eqref{eq:net-gron} with $L=\Phi_N(t)$
forces $\int_0^t\Phi_N(u)\dd u\ge-\log(T-t)-C_N$ at each fixed
$N\ge0$. The next result concerns different solutions.

\begin{cor}\label{cor:net-large}
Fix $0<\beta<1$, $\nu>0$, $N_0,B>0$, $\eta>0$ and $s>5/2$.
There is a global smooth solution with $\norm{\theta_0}_\infty<\eta$
and a time $0<t<\eta$ such that
\[
 \norm{\theta(t)}_{\dot H^s}>B\norm{\theta_0}_{\dot H^s},\qquad
 \inf_{0\le N\le N_0}\int_0^t\Phi_N(u)\dd u>B .
\]
\end{cor}
\begin{proof}
For $0\le\delta\le1$ use $W_\delta(r)=(\delta+r)^6$ throughout
the definition of $R_q$, writing $R_q^\delta$ and $\Phi_N^\delta$.
The row bound and identity in \eqref{eq:net-work} hold with
the same constant by the identical convexity argument. Remove
the unit modes from the energy by setting
\[
 E_\delta=\sum_{|q|>1}\big(W_\delta(|q|)-W_\delta(1)\big)|a_q|^2.
\]
Subtracting a constant weight does not change the nonlinear
work. All rows on the unit shell vanish. On $|q|\ge\sqrt2$,
$W_\delta(|q|)+W_\delta(1)|q|^\beta$ is at most an absolute
constant times $W_\delta(|q|)-W_\delta(1)$. It follows that
\[
 E_\delta'\le C\big(\Phi_0^\delta+\nu\big)E_\delta .
\]
For the preceding data, \eqref{eq:shear-band} gives
$E_\delta(S/A)\ge c S^6 E_\delta(0)>0$, uniformly in $\delta$.
Gronwall's inequality yields
$\int_0^{S/A}\Phi_0^\delta\dd u\ge c'\log S-C$.

Take $A$ sufficiently large for both this bound and
\eqref{eq:shear-gain}. For an integer $K>N_0$ set
$\theta_K(t,x)=K^{\beta-1}\theta(K^\beta t,Kx)$.
This preserves the viscosity and the ratio of homogeneous norms.
The coefficients are supported on $K\Z^2$. At outputs off this
lattice all rates vanish. For $0\le N\le N_0$ substitution gives
\[
 R_{Kq}(N,t;\theta_K)=K^\beta R_q^{1/K}(0,K^\beta t;\theta),
 \qquad \Phi_N(t;\theta_K)=K^\beta\Phi_0^{1/K}(K^\beta t;\theta).
\]
Thus the integrated lower bound survives at $t=S/(AK^\beta)$.
Increasing $K$ now makes both the initial supremum norm and this
time smaller than $\eta$.
\end{proof}

The homogeneous norm in this corollary need not be small initially.
The argument gives finite growth on each member of a family and
does not construct an infinite succession of transfers on one path.

%% file: verification.tex
\section{Scope of the formalization}\label{sec:formal}

The main Lean~4 statements concern the square torus. The independent
specification in \code{Spec.lean} imports only Mathlib. It uses real
periodic functions, Fourier integrals and a pointwise equation on
closed time intervals. The predicate \code{firstFailure} requires
smooth existence up to every earlier time and excludes \emph{every}
smooth solution with those data through the endpoint. The proofs
connect this definition to the coefficient evolution and prove
local existence and uniqueness.

Here are the entry points in \code{Solution.lean}, with the
namespace \code{PeriodicSQG} omitted.
\begin{itemize}
\item \code{alternative} gives the lifespan alternative, the cubic
estimate in Theorem~\ref{thm:floor} with a uniform positive constant
for $3/4\le\beta\le1$, the rates in Proposition~\ref{prop:rates}
and failure of summability on the trace.
\item \code{allPowers} gives the choice $\gamma=4-\beta$ for
$0<\beta\le1$, both rates with positive constants and the weighted
terminal and independent-limit assertions for $q=2$.
\item \code{logarithmic} gives \eqref{eq:logfloor} for
$\alpha=7$ by \eqref{eq:max-ladder}. It proves convergence of
the series with the equivalent weight
$(16+2\max\{0,\log(N/r)\})^{10}\min(r,N)^5/r$ for $r>0$.
\item \code{adaptive} proves both estimates of
Theorem~\ref{thm:ladder}. Its linear weights $16+i$ differ from
$1+i$ by a factor between one and sixteen. The real powers $q>3$
use the same radial weight as above with ten replaced by $q$.
The cutoff threshold is common to all $q$. The proof bounds
finite weighted sums of adjacent differences at each contact
instead of integrating running suprema.
\item \code{shells} proves the extension to all finite $q>0$ in
Corollary~\ref{cor:growth}, including the same trace for all $q$.
\item \code{stability} proves global existence and uniqueness
under the hypotheses of Theorem~\ref{thm:global}.
The envelope and uniform fifth-order bound occur in the
coefficient theorem \code{DSQG.Endpoint.global\_of\_critical}.
\item \code{largeData} gives the data, fixed parameters, large
Fourier tail and generation of a new mode in
Theorem~\ref{thm:large}. The constructed witness has
finite Fourier support. The public conclusion does not require
this additional property.
\item \code{oscillatory} and \code{fastTransfer} give both parts of
Corollary~\ref{cor:two-fast}. These statements refer to the
compressed profiles as functions of physical position. The second
one includes all three initial Fourier coefficients, global
existence and the strict lower bound at sufficiently small positive times.
\item \code{oddComparison} proves Proposition~\ref{prop:odd}
for the physical scalar and its Fourier velocity. It includes
persistence of oddness, arbitrary real $\sigma$ and one-sided
endpoint derivatives.
\item \code{directedTransfer} proves both directions of
Theorem~\ref{thm:net} with the inhomogeneous cubic weight.
The signed sums converge absolutely. The receding disk and the
primitive estimate are in \code{DSQG.Directed}.
\item \code{transientTransfer} proves Proposition~\ref{prop:net-example},
including the open interval of positive times.
\item \code{shearStability} proves Theorem~\ref{thm:shear-explicit}
for the maximum weight at $m=3$. The statement includes summability
of both initial energies and of the weighted energy at each
nonnegative time.
\item \code{shearWaves} proves Corollary~\ref{cor:shear-waves}.
See also \code{DSQG.Shear.waves\_separation} for the subsequent inequality.
\item \code{shearRise} proves Proposition~\ref{prop:shear-rise},
including global smoothness and strict increase for all sufficiently
small positive times.
\end{itemize}
Theorem~\ref{thm:transport-rate}, the general-$m$ estimate of
Theorem~\ref{thm:shear-stable}, the moving band in
Theorem~\ref{thm:shear-growth} and Corollary~\ref{cor:net-large}
are analytic arguments outside these formal statements.
The coefficient theorem
\code{DSQG.Anisotropic.global\_of\_prepared} proves
Proposition~\ref{prop:short} with strict smallness on each finite
sum. The larger class in Theorem~\ref{thm:moving}, including the
coordinate change and the perturbation argument, is proved only
in the article.

The coefficient theorem \code{DSQG.Power.cover\_window} gives
the weighted count in Proposition~\ref{prop:cover}.
In the formal statements divergence at the terminal time is expressed by failure of
summability, since Lean assigns a default value to a sum when
convergence fails. At regular times the necessary summability
follows from rapid decay.

The analytic proofs allow arbitrary $2s<\gamma<4$.
Only the specified choices are covered by the formal results here.
The transfer of the spectral estimates to the plane, the imposed
affine drift calculation and Proposition~\ref{prop:jump} are
analytic arguments. The plane profile theorem has a separate Lean
proof in the namespace \code{DSQG.Profile.Sheet}. Its entries are
\code{Extension.fractional\_gain}, \code{Extension.physical\_threshold}
and \code{physical\_sheet\_exclusion}. They use the extension
conditions stated in Section~\ref{sec:profile}.

The namespace \code{DSQG.Fisher} treats Section~\ref{sec:fisher}.
The formal hypotheses specify the harmonic problem in logarithmic
coordinates, including its differentiated equation, two-sided
angular regularity near the closed sector, and the integrability
conditions. They allow differentiation in similarity time with a
locally integrable majorant in the radial variable.
The results \code{physical\_exclusion}, \code{scaled\_antitone}
and \code{no\_bounded\_ancient} prove the stationary obstruction,
monotonicity and the time-dependent obstruction, respectively.
The example \code{Pole.admissible} checks all the spatial hypotheses
at a nonzero input. The periodic proofs are
independent of the plane models. Neither possible outcome of the
general regularity problem has been proved here.

\section*{Attribution and verification}
The comparison in Section~\ref{sec:scaling} draws on
the inviscid works~\cite{Sil,Xu}, with source revisions listed below.
The project includes version locks, a theorem map and local checks.
OpenAI Codex and parallel AI agents contributed substantially to the
research, proofs, writing, Lean code and verification. No independent
human review or external certification is claimed. The original text
and code are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Third-party materials retain their licenses.

%% file: references.tex
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doiref}[2]{\href{https://doi.org/#1}{#2}}